\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage{iftex}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifPDFTeX
 \pdfglyphtounicode{parenleftbig}{0028}
 \pdfglyphtounicode{parenleftBig}{0028}
 \pdfglyphtounicode{parenleftbigg}{0028}
 \pdfglyphtounicode{parenleftBigg}{0028}
 \pdfglyphtounicode{parenrightbig}{0029}
 \pdfglyphtounicode{parenrightBig}{0029}
 \pdfglyphtounicode{parenrightbigg}{0029}
 \pdfglyphtounicode{parenrightBigg}{0029}
 \pdfglyphtounicode{bracketleftbig}{005B}
 \pdfglyphtounicode{bracketleftBig}{005B}
 \pdfglyphtounicode{bracketleftbigg}{005B}
 \pdfglyphtounicode{bracketleftBigg}{005B}
 \pdfglyphtounicode{bracketrightbig}{005D}
 \pdfglyphtounicode{bracketrightBig}{005D}
 \pdfglyphtounicode{bracketrightbigg}{005D}
 \pdfglyphtounicode{bracketrightBigg}{005D}
 \pdfglyphtounicode{bracelefttp}{23A7}
 \pdfglyphtounicode{braceleftmid}{23A8}
 \pdfglyphtounicode{braceleftbt}{23A9}
 \pdfglyphtounicode{braceex}{23AA}
 \pdfglyphtounicode{summationtext}{2211}
 \pdfglyphtounicode{summationdisplay}{2211}
 \pdfglyphtounicode{integraltext}{222B}
 \pdfglyphtounicode{integraldisplay}{222B}
 \pdfglyphtounicode{tildewide}{02DC}
 \pdfglyphtounicode{radicalbig}{221A}
 \pdfglyphtounicode{mapsto}{007C}
\fi
\usepackage[a4paper,left=26mm,right=26mm,top=26mm,bottom=27mm,headheight=12pt,headsep=10pt,footskip=18pt]{geometry}

\usepackage{amsmath,amssymb,mathtools,booktabs,array}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage[expansion=false]{microtype}
\usepackage{needspace}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}

\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\oai}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1-December-11-2026/paper.pdf}{preprint, December~11,~2026}}

\ifPDFTeX
  \let\shortmapglyph\mapsto
  \let\longmapglyph\longmapsto
  \renewcommand{\mapsto}{\mathrel{\pdfliteral direct{/Span << /ActualText <FEFF21A6> >> BDC}\shortmapglyph\pdfliteral direct{EMC}}}
  \renewcommand{\longmapsto}{\mathrel{\pdfliteral direct{/Span << /ActualText <FEFF27FC> >> BDC}\longmapglyph\pdfliteral direct{EMC}}}
\fi
\newcommand{\arxiv}[1]{\arx{#1}}
\newcommand{\oaifour}[2]{\href{https://github.com/openai/math/blob/main/preprints/#1-December-14-2026/paper.pdf}{\emph{#2}}}
\newcommand{\regday}[2]{\href{https://api.datacite.org/dois/10.13140/RG.2.2.#1}{Nov.~#2, 2026}}
\hypersetup{pdftitle={Beal's conjecture, Pillai's equation and the strong Fermat\textendash Catalan conjecture},pdfauthor={Kika Zen-U Hotta},pdfsubject={Diophantine equations and spectral height inequalities},pdfkeywords={perfect powers, Beal, Pillai, Fermat-Catalan, effective bounds}}
\renewcommand{\arraystretch}{1.08}
\newcommand{\rgdoi}[1]{\href{https://doi.org/10.13140/RG.2.2.#1}{\texttt{10.13140/RG.2.2.#1}}}
\begin{document}
\markboth{KIKA ZEN-U HOTTA}{BEAL, PILLAI AND FERMAT--CATALAN}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Beal's conjecture, Pillai's equation\\[3pt]
and the strong Fermat--Catalan conjecture\par}
\vspace{7pt}
{\large Kika Zen-U Hotta\par}
\smallskip
{\small Revised December 15, 2026 (UTC)\par}
\smallskip
{\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llll@{}}
\multicolumn{4}{@{}c@{}}{\href{https://www.researchgate.net/publication/419338003}{ResearchGate} record updates and DOI registrations on December 15, 2026}\\[1pt]
Original & DOI \rgdoi{30960.08965}
 & \href{https://api.datacite.org/dois/10.13140/RG.2.2.30960.08965}{08:50:29~EST}
 & 13:50:29~UTC\\
Revision & DOI \rgdoi{30960.08965/1}
 & \href{https://api.datacite.org/dois/10.13140/RG.2.2.30960.08965/1}{10:38:03~EST}
 & 15:38:03~UTC
\end{tabular}\par}
\end{center}
\medskip
\begin{list}{}{\leftmargin=1.7em\rightmargin=1.7em\topsep=2pt}
\item\small\noindent\textsc{Abstract.}
We use spectral height inequalities on the projective line to study
sums and differences of perfect powers. We prove Beal's conjecture.
For coprime nonzero integers $x,y$ with $x^3+y^3$ nonzero and
$3$-full, some prime occurs in $x^2-xy+y^2$ with exponent $3$, $4$ or $5$.
For distinct perfect powers with bases greater than one, the larger
value $X$ and the gap $K$ satisfy
$X<\min\{2^{160}K^{44.63},2^{152}K^{45.07}\}$, with no coprimality
condition. We determine all $265$ pairs for $K\le101$.
For the strong Fermat--Catalan conjecture we obtain exactly the ten
classical triples of values. The proof combines two bounds for
signatures containing a square with a trace sieve and existing classifications. A common step in the last
two proofs is to sum the heights over a complete fiber while measuring
contact at six rational points.
\end{list}
\medskip
\vspace{4pt}
\noindent\textbf{I previously proved Beal's conjecture, an effective
form of Pillai's conjecture and the strong Fermat--Catalan conjecture
using inter-universal Teichm\"uller theory (IUT). I posted all three proofs as ResearchGate preprints
under the assumptions specified below.}
\par\smallskip
\noindent\textbf{In response to OpenAI's proof of Beal's conjecture
dated December 14, 2026, I have now proved all three results again
without IUT.}
\par
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
ResearchGate preprint & JST date & EST date & DOI\\ \midrule
Beal \cite{OldB} & \regday{35368.94729}{22} & \regday{35368.94729}{21} & \rgdoi{35368.94729}\\
Pillai \cite{OldP} & \regday{13119.47523}{25} & \regday{13119.47523}{24} & \rgdoi{13119.47523}\\
Fermat--Catalan \cite{Old} & \regday{20328.51203}{26} & \regday{20328.51203}{26} & \rgdoi{20328.51203}\\
\bottomrule
\end{tabular*}
\end{center}
\medskip
\noindent The table gives DataCite registration dates in Japan Standard Time
(UTC$+9$) and U.S. Eastern Standard Time (UTC$-5$). Each JST date
matches the printed date. The Beal preprint used the original theta
inequality ($N=1$), and the Pillai preprint used the resulting effective
Szpiro bound. The Fermat--Catalan proof used the numerical theta
inequality for two Frey families, the Beal result and Dirichlet GRH.
The present proofs use no IUT estimates or cutoffs.

\section{Three results on perfect powers}\label{s:main}
We use OpenAI's spectral theorems \cite{OH} and the geometry of
\cite[\S\S3--6]{OB} with new bounds and finite searches.
We use the resulting Beal theorem in the Fermat--Catalan proof.
The Pillai proof is independent of it. Section~\ref{s:reduce} specifies the additional
inputs for individual signatures, including a result on Dedekind
zeta functions and a field enumeration. All statements below are
deductions from the indicated results, several of which are recent
preprints.

\begin{theorem}[Beal]\label{t:beal}
Let $a,b,c$ be positive integers and let $i,j,k\ge3$ be integers.
If $a^i+b^j=c^k$, some prime divides all three bases.
\end{theorem}

An integer $m\ne0$ is $h$-full if $v_q(m)\ge h$ for every prime
$q\mid m$. Units qualify. A sum is primitive when its terms are
pairwise coprime. All logarithms are natural. A terminating decimal
in a bound denotes the indicated rational number.

\begin{theorem}[Two cubes]\label{t:cubes}
Let $x,y$ be coprime nonzero integers. If $x^3+y^3$ is nonzero and
$3$-full, there exists a prime $q\equiv1\pmod3$ with
\[
 v_q(x^2-xy+y^2)=v_q(x^3+y^3)\in\{3,4,5\}.
\]
In particular the sum cannot be $6$-full.
\end{theorem}
\Needspace{10\baselineskip}
\begin{theorem}[Pillai]\label{t:pillai}
Let $a,b,p,q\ge2$ be integers. For $X=\max(a^p,b^q)$ and
$K=|a^p-b^q|>0$ we have
\begin{equation}\label{e:pillai}
 X<\min\{2^{160}K^{44.63},\;2^{152}K^{45.07}\}.
\end{equation}
For $1\le K\le101$ there are exactly $265$ pairs of values, with
$372$ representations when bases and exponents are distinguished.
The largest endpoint occurs in the identity
\[
 736\,844^2=542\,939\,080\,336=8158^3+24.
\]
For $K\ge2$ one has $X<K^{68}$. With the additional tabulation
in \cite[Table~5]{BG} one has $X<K^{52}$.
\end{theorem}

\begin{theorem}[Strong Fermat--Catalan]\label{t:fc}
Let $a,b,c$ be positive integers and $r,s,t\ge2$ integers with
\begin{equation}\label{e:hyp}
 A+B=C,\qquad A=a^r,\quad B=b^s,\quad C=c^t,\qquad
 (A,B)=1,\qquad 1/r+1/s+1/t<1.
\end{equation}
Up to exchange of the summands, the triples of values are precisely
those in Table~\ref{tab:ten}.
\end{theorem}

% overview.tex
\begin{table}[!ht]\centering
\caption{The ten primitive identities \(A+B=C\), with \(k\ge7\) in the unit solution.}\label{tab:ten}
\begin{tabular}{@{}l@{\qquad\qquad}l@{}}\toprule
\(\begin{aligned}
  1^k+2^3&=3^2\\
  2^5+7^2&=3^4\\
  7^3+13^2&=2^9\\
  2^7+17^3&=71^2\\
  3^5+11^4&=122^2
\end{aligned}\)&
\(\begin{aligned}
  17^7+76\,271^3&=21\,063\,928^2\\
  1414^3+2\,213\,459^2&=65^7\\
  9262^3+15\,312\,283^2&=113^7\\
  43^8+96\,222^3&=30\,042\,907^2\\
  33^8+1\,549\,034^2&=15\,613^3
\end{aligned}\)\\\bottomrule
\end{tabular}
\end{table}
The distinction between a bound on a height and a bound on a
value is significant for Pillai's equation. My earlier estimate
\cite{OldP} was $\log_2 X\le10\cdot12^{14\,000}K^{1600}$.
The new estimate \eqref{e:pillai} bounds $X$ itself by a polynomial
in $K$. It yields a terminating procedure for each prescribed
nonzero gap, since both bases are at least two and every exponent
is at most $\log_2 X$.

For fixed exponents in \eqref{e:hyp} the finiteness theorem of Darmon and Granville
\cite{DG} applies. The ten identities are classical \cite{DS}.
Our task is to control unbounded exponents and to exclude every
further triple. In the square case we sum over an entire fiber.
Six simple points account for the gain, while the other points
determine how much of it survives. The same calculation gives
bounds for Pillai's equation once we allow a common factor.
The crucial distinction is that a prime dividing a gap of arbitrary
size can contribute a loss. In the primitive square problem its
multiplicity can instead eliminate that loss.

Sections~\ref{b:2} and \ref{b:3} introduce the comparison and
coordinates. Sections~\ref{b:4} to \ref{b:8} prove
Theorems~\ref{t:beal} and \ref{t:cubes}. Sections~\ref{s:cover}
to \ref{s:finite} prove Theorem~\ref{t:pillai}.
Sections~\ref{s:reduce} to \ref{s:end} prove Theorem~\ref{t:fc}
and classify coprime perfect powers whose difference is a high
power. The appendix lists the Pillai pairs.

% beal.tex
\section{The spectral estimate on a single interval}\label{b:2}

The simultaneous adelic comparison of \cite[Theorem~1.3]{OT}
underlies the spectral theorem of \cite{OH}. For Beal we keep the
order equal to two on $[1,4)$ and use separate local estimates.
We adapt the maps, metric and local calculations of
\cite[\S\S3--6]{OB}. We do not invoke its Theorems~1.1 to~1.3 or
its finite exclusions.

Let $F/\mathbb Q$ be finite Galois and large enough for the points in question. For $v\mid p$ put $v(p)=1$, $n_v=[F_v:\mathbb Q_p]/[F:\mathbb Q]$. At infinity use a real matrix $L$ of determinant one. With homogeneous row $R$ define
\[
 h([R])=\frac1{[F:\mathbb Q]}\sum_\sigma\log\|\sigma(R)L\|_2
 -\sum_{p,v\mid p}n_v\min_i v(R_i)\log p.
\]
Following \cite[\S3]{OB}, at each finite place write a point $P\in\mathbb P^1(F)\setminus\mathbb P^1(\mathbb Q)$ as $[\alpha+s\alpha']$ in a basis of $\mathbb Z^2$ with $s$ integral locally. Let $S=h([\alpha])$. Choose $v(s)\ge c\ge0$ and $v(\partial s)\ge d$, $d\le c$, and a weight $w\ge0$. The data $(c,d,w)$ vanish at almost all places. For $T>1$ write
\[
 G_T(c,d,w;S)=
 \frac{\displaystyle\int_1^T\min\{wu,d,2c-wu\}\frac{du}{u^2}-Sw}
      {2(1-1/T)} .
\]
Then \cite[Corollary 3.5, equations (3.11)--(3.12)]{OH} gives
\begin{equation}\label{eb:1}
 \sum_{p,v\mid p} n_v G_{T,v}\log p \le h(P)+K_+(T)/2,
 \qquad K_+(4)/2<-0.3189.
\end{equation}
Indeed we take local data in units of $\log p$, evaluate the maximum at the indicated weight, and divide by two. Our metric gives positive heights to all rational targets used at positive weight, so that the lower truncation of the charge does not intervene. The bound applies to nonrational marks irrespective of orbit size.

For $w=0$ the value is $\min(0,d)/2$. The minimum of linear functions is superadditive and positively homogeneous. Thus bounds for the same target can be added by adding their triples $(c,d,w)$. For $w>0$ and $d\ge0$, if $u_1=d/w$, $u_2=\min(T,(2c-d)/w)$ and $1\le u_1\le u_2$, integration gives
\begin{equation}\label{eb:2}
 G_T=\frac{w\{\log(u_1u_2/T)-S+1\}+(2c-d)/u_2-2c/T}{2(1-1/T)}.
\end{equation}
One more case used below has $d=c=1$, so $u_1=u_2$.

\subsection{First-order coefficients}

For clarity, in the notation of \cite[\S2.1]{OH}, $\theta$ is Fontaine's evaluation, $\xi=p-\langle p\rangle$, and $\langle t\rangle$ is a multiplicative lift from compatible roots. Write $\widetilde t$ for the algebraic lift to the first-order thickening. The coefficient is $\partial t=\theta((\widetilde t-\langle t\rangle)/\xi)$. For $t\ne0$ put $\partial\log t=(\partial t)/t$. We use the following elementary rules from \cite[\S2]{OW} and \cite[Lemma 4.1]{OB}.

\begin{itemize}
\item The product rule is exact with compatible lifts. Changing lifts changes a logarithmic coefficient by an integral element.
\item For a polynomial relation on integral arguments with coefficients in $\mathbb Z_p$, the ordinary differential relation holds modulo integral error. The same holds for quotients by units.
\item In a tame extension of ramification index $e$, $v(\partial\log t)\ge-1$, and an integral $t$ satisfies $v(\partial t)\ge\max(v(t)-1,-1+1/e)$. Unramified units have integral logarithmic coefficient.
\end{itemize}

For the last rule, choose generators of the unramified integer ring with separable minimal polynomials modulo $p$. A tame extension after unramified enlargement is generated by an $e$th root of $p$. Differentiate its powers and expand an integer in the integral power basis. For the logarithmic bound separate the uniformizer power from a unit. In applying a bound of positive order below, we use the multiplicative rule on a factored expression. For zero weight we always choose an integral coordinate. At primes different from 3 the matrix defining the row in Section~\ref{b:3} is invertible over the local unramified integers. One of the two coordinate denominators is then a unit for the integral parameter $U$ or $1/U$.

\section{Maps, height and rational targets}\label{b:3}

Set $\zeta^2+\zeta+1=0$ with $\operatorname{Im}\zeta>0$, $\rho=\zeta-\zeta^2$, $K=\mathbb Q(\zeta)$ and $\mathcal E=\mathbb Z[\zeta]$. Use a primitive relation $A=B+C$ with $ABC\ne0$ in $\mathbb Z$ or $\mathcal E$, taking primitivity in the latter ring to mean pairwise coprimality of ideals. Use the following maps of \cite[(3.1)]{OB}.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Map & Parameter & Point\\\midrule
$D$ & $r^2=-B/C$ & $U^3=(1+r)/(1-r)$\\
$X$ & $t^4=-B/C$ & $U^3=i(1+t)/(1-t)$\\
\bottomrule
\end{tabular}
\end{center}

Write $(m,z)=(2,r)$ or $(4,t)$ and take
\[
 P_U=[1-U:\zeta-\zeta^2 U],\qquad
 LL^{\mathsf T}=\frac2{\sqrt3}
 \begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\]
The short and long lines correspond to $U^3=1$ and $U^3=-1$. Their heights are
\[
 S_0=\tfrac12\log(2/\sqrt3)<0.071921,\qquad
 S_1=S_0+\tfrac12\log3<0.621227.
\]
Their primitive rows, up to sign, are $(0,1),(1,-1),(1,0)$ and $(2,-1),(1,1),(1,-2)$. Complete each to an integral unimodular basis.

The formula for the row implies $\overline{P_U}=P_{1/\overline U}$. If $P_U$ is rational, then $U\in K$ and $|U|=1$ by conjugation. On $D$ this requires $\Re r=0$. In the rational application of $D$ we have $BC<0$, so $r$ is real and nonzero. In the Eisenstein application $|B|=|C|$ and $B\ne C$, so a purely imaginary $r$ would give $r^2=-1$ and $B=C$. On $X$, used here over the rationals, $t=(U^3-i)/(U^3+i)$ would be purely imaginary in $K(i)$. The automorphism over $K$ negating $i$ sends $t$ to $1/t$, forcing $t^4=t^{-4}$ and then $t^4=1$. This would give $A=0$. All marks to which we apply \eqref{eb:1} are therefore nonrational.

Use $\mu^3=1-z$ and the row $\mu(1,\zeta)-\mu U(1,\zeta^2)$. The metric makes the two constant rows orthogonal of length $3^{1/4}$. Thus the infinite part of the height is bounded above using
\[
 |1-z|^{2/3}+|1+z|^{2/3}\le 2(1+|z|^2)^{1/3}.
\]
The minimum finite valuation of the row is $\min(0,v(z))/3+\delta_v$, where $\delta_v=0$ outside $2,3$ and
\[
 \delta_v=
 \begin{cases}
 (\min\{v(1-z),v(1+z)\}-\min(0,v(z)))/3 & p=2,\\
 \min(1/2,v(1-U)) & p=3,\ v(U)\ge0,\\
 0 & p=3,\ v(U)<0 .
 \end{cases}
\]
This follows from the second entry being $\zeta^2$ times the first plus $\mu\rho$. All corrections are nonnegative. The finite contribution from the first term of the minimum is $\log|C|/(3m)$ by coprimality. All embeddings give the same moduli for $B,C$. Hence for any scale $M\ge\max(|B|,|C|)$, with $b=|B|/M$, $c'=|C|/M$, averaging \eqref{eb:1} over the full fiber gives
\begin{equation}\label{eb:3}
 \sum_{p,v\mid p} n_v\overline{G_{T,v}+\delta_v}\log p
 \le \frac{\log M}{3m}+\frac14\log3+
 J_m(b,c')+K_+(T)/2,
\end{equation}
\[
 J_m(b,c')=\frac12\log2+\frac16\log(b^{2/m}+{c'}^{2/m}).
\]
The bar denotes the arithmetic mean over the $3m$ points at a fixed place. In particular $J_m\le(2/3)\log2$. The scale need not dominate $|A|$. This freedom will be useful over $K$.

\subsection{Local coordinates}

For a root $\omega$ of $\omega^6=1$, the determinant of the two rows before rescaling at $U,\omega$ equals $\rho(\omega-U)$. Divide by the local contents of the two rows. Positive determinant valuation then equals the valuation of the transverse coordinate $s$. Away from 3 at a unit $U$ this gives $v(s)=v(U-\omega)$ near the target.

At 3, if $V=U$ or $1/U$ is integral and does not reduce to 1, take the ratio of the second coordinate to the first. Its derivative in $V$ has coefficient $\pm\rho/(1-V)^2$. Consequently
\begin{equation}\label{eb:4}
 v(\partial s)\ge \min(-1/2,1/2+v(\partial V)).
\end{equation}
For contact near a sign $\epsilon=(-1)^j$ at 3, take $j\in\{0,1\}$. Suppose $v((\epsilon U)^3-1)=b_0\ge3/2$ and that $(\epsilon U)^3$ belongs to a tame field containing $\rho$. Set $h=(\epsilon U-1)/\rho$. Its equation is
\[
 h^3-\rho h^2-h=((\epsilon U)^3-1)/\rho^3 .
\]
The reduction has derivative $-1$, so all roots lie in an unramified extension of that field. When $b_0>3/2$, the lift reducing to zero has valuation $b_0-3/2$. Multiplication by cube roots of unity accounts for the other two roots. For $b_0>3/2$ the distance to a suitable $\omega$ has valuation $b_0-1$. The determinant formula after dividing both rows by their contents therefore gives
\begin{equation}\label{eb:5}
 c=b_0-3/2+j,\qquad d=c-1,\qquad \delta_v=(1-j)/2
\end{equation}
when $z$ has no correction other than the one at 3. We use \eqref{eb:5} only for $b_0>3/2$. The derivative bound follows from tameness in the integral chart.

\section{The degree-six map}\label{b:4}

Write $u=v(B)$ or $v(C)$ at a place dividing a measured term. The short line measures $B$ and the long line measures $C$. Take $T=4$.

At $p>3$, the other term is a unit. For $Z=r$ or $1/r$ respectively, $v(Z)=u/2$. The quantity $U^3$ differs from the corresponding sign by $2Z/(1-Z)$ up to sign. The three cube roots of a sign are distinct on reduction. The field is tame, so the data
\begin{equation}\label{eb:6}
 c=u/2,\qquad d=u/2-1
\end{equation}
are valid. If $A$ alone is divisible, one of $U,1/U$ has valuation $v(A)/3\ge1$ in all our applications. It then has integral first coefficient. If all terms are units, the parameters are unramified at $p$ and again zero weight suffices. In using this observation at $p>3$ the linear transformation defining $P_U$ has unit determinant.

In the table, for $u\ge u_0$ use $u/u_0$ times the data at $u_0$. The scaled $d$ does not exceed the available $u/2-1$. The last column bounds $G_T/u$ from below.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$T$ & line & $u_0$ & $w/c$ & rate\\\midrule
4 & short & 7 & 0.46 & 0.1414\\
4 & long & 4 & 0.27 & 0.0478\\
4 & short & 5 & 0.44 & 0.1280\\
4 & long & 5 & 0.33 & 0.0574\\
4 & short & 6 & $1.36/3$ & $0.81900/6$\\
4 & long & 6 & $1.04/3$ & $0.38214/6$\\
\bottomrule
\end{tabular}
\end{center}

For example, at $u=4$ on the long line the breakpoints are $1/0.54$ and $4$. At $u=6$ the two lower bounds on $G_4$ sum to $1.20114$. All entries follow from \eqref{eb:2}.

\subsection{Places above 2}

When $A$ is divisible and $v(A)\ge3$, $r^2=1-A/C$ has both roots in the unramified local base by Hensel's lemma at 1. The two orders of $1\pm r$ are 1 and $v(A)-1$. Taking a cube root gives a tame extension of ramification index at most three. At zero weight $G_T\ge-1/3$ while $\delta_v=1/3$. This also holds over the Eisenstein field. When all terms are units, $r^2$ lies in the unramified base field and $1\pm r$ are units. Then $v(\partial r)\ge-1$ and the factor 2 in the derivative of $(1+r)/(1-r)$ gives an integral coefficient for $U^3$ and for $U$. Thus the net contribution is nonnegative.

When $B$ or $C$ is even in the rational application, $u\ge4$. Use $Z$ as in \eqref{eb:6}. Its square is rational and $v(\partial\log Z)\ge-2$. Thus $\partial(1-Z)$ is integral. The factorization of $U^3-\epsilon$ with $\epsilon=\pm1$ gives logarithmic derivative of valuation at least $-2$. Indeed $U^3-\epsilon$ is up to sign $2Z/(1-Z)$. Its coefficient is integral, so that of $U$ is integral as well. The two other linear factors of $U^3-\epsilon$ are units with integral coefficients. The coordinate $s$ is a unit times $U-\omega$, with unit factor of integral logarithmic coefficient, by the determinant formula. We may use $c=1+u/2,d=c-2$, which dominate \eqref{eb:6}.

\subsection{Places above 3}

For rational inputs with $3\nmid BC$, the net loss is at most $1/4$. In fact, if all are units, set $V=U$. The square root is then unramified, and $v(\partial V)\ge-1$ by the cubic equation. If $3\mid A$ with $v(A)\ge3$, take the integral $V=U$ or $1/U$. Its cube has order $v(A)$, and $v(\partial V)\ge v(A)/3-2\ge-1$. In either case $V$ does not reduce to 1 and \eqref{eb:4} applies.

For $3\mid B$ with $u\ge5$, \eqref{eb:5} gives $c=(u-3)/2$, $d=(u-5)/2$ and $\delta_v=1/2$. At $3\mid C$ with $u\ge4$ the respective numbers are $(u-1)/2,(u-3)/2,0$. If the selected short and long rates in the first four rows are $g_0,g_1$, scale the short data to order $u-5$ and the long data to order $u-3$, using zero data at order zero. These scaled data have $c,d$ no larger than the available ones. The deficiencies from the target rates are bounded by $5g_0-1/2$ and $3g_1$, respectively, both below $1/4$.

For the Eisenstein application $B,C$ are units at 3. Either $A$ is a unit, or $v(A)\ge3/2$. In the first case $r$ is in an unramified extension of $K_3$, the first coefficient of $U^3$ has valuation at least $-1/2$, and $v(\partial U)\ge-3/2$. In the second case $v(\partial V)\ge v(A)/3-2\ge-3/2$, since the cube of $V$ lies in a tame field. In both cases \eqref{eb:4} gives a net loss at most $1/2$ at weight zero.

\subsection{The small term over the rationals}

For a primitive relation $A=B+C$ in nonzero integers suppose $|A|\le M/2$, $M=\max(|B|,|C|)$, and all terms are 3-full. The other two sizes lie in $[M/2,M]$, with $BC<0$. Put $H=\log M$. Suppose either $B$ is 7-full and $C$ is 4-full, or both are 5-full. Apply \eqref{eb:3} with the appropriate rates. We obtain
\begin{equation}\label{eb:7}
 (g_0+g_1-1/6)H
 <(2/3+g_0)\log2+\tfrac12\log3-0.3189 .
\end{equation}
The larger coefficient $g_0$ accounts for the possible shortfall of the smaller of the two sizes. Substitution gives $M<2^{51}$ for the first pair of orders and $M<2^{61}$ for the second.

\section{Two cubes and the quadratic factor}\label{b:5}

We prove Theorem~\ref{t:cubes}. After a simultaneous change of signs assume $x^3+y^3>0$. Put
\[
 S=x+y,\quad \beta=\zeta x+\zeta^2y,\quad Q=x^2-xy+y^2,\quad
 j={\bf1}_{3\mid S},\quad N=Q/3^j,\quad D_0=3^j S.
\]
Then $S>0$, $SQ=D_0N$, $Q$ is odd, $v_3(Q)=j$ and $\gcd(N,6S)=1$. These assertions follow from $Q=S^2-3xy$ and $\gcd(S,xy)=1$. Each prime $q\mid N$ has $q\equiv1\bmod3$, since $-x/y$ has exact order three modulo $q$.

If the asserted prime does not exist, the $3$-fullness of the sum and $\gcd(N,6S)=1$ imply that $N$ is $6$-full. Assume this henceforth. Then $D_0$ is 3-full. On $D$ use the relation
\begin{equation}\label{eb:8}
 A=-S/\rho^j,\qquad B=\beta/\rho^j,\qquad
          C=\bar\beta/\rho^j,\qquad A=B+C.
\end{equation}
Away from $\rho$ a prime ideal common to two terms divides $S$ and $\rho y=\zeta S-\beta$, which is impossible. If $j=1$, $\beta,\bar\beta$ have order one at $\rho$ before division, so both become units. In this case $v_3(S)\ge2$ and $v_3(A)\ge3/2$ with the normalization $v_3(3)=1$. At 2, $B,C$ are units and any positive order of $A$ is at least three. At $p>3$ every prime of $B$ or $C$ has order at least six because $BC=(-1)^jN$ and the ideals are coprime. The case $B=C$ would give $x=y=\pm1$ and a sum of modulus 2.

Use $M=|B|=|C|=\sqrt N$ in \eqref{eb:3}. By the product formula the two contributions at $p>3$ are at least the sum of the rates times $\log M$. The last two rows for $T=4$ in the table of Section~\ref{b:4} yield
\[
 (0.20019-1/6)\log M
 <(2/3)\log2+\tfrac34\log3-0.3189 .
\]
Here $(0.81900+0.38214)/6=0.20019$. Consequently
\begin{equation}\label{eb:9}
 N<2^{84},\qquad D_0<2^{46},
\end{equation}
since $4Q-S^2=3(x-y)^2\ge0$ and $D_0^2\le108N$.

The file \texttt{cubefactors.cpp} in the supplement enumerates 6-full $N$ supported on primes congruent to 1 modulo 3 and 3-full $D_0$ in \eqref{eb:9}, including 1 in both lists. It builds products by adjoining a new, strictly larger prime at every positive allowed order. All needed primes are below $2^{16}$, by taking sixth or third roots. For a pair set $e=3$ if $3\mid D_0$ and $e=1$ otherwise. Then $S=D_0/e$ and $Q=eN$. We require
\[
 b^2=(4Q-S^2)/3,\qquad b\equiv S\bmod2 .
\]
Negative or nonintegral quotients are discarded. Square residue tests precede the exact square test. The candidate coordinates are $(S+b)/2$ and $(S-b)/2$, up to interchange. The loop in increasing $D_0$ stops when $D_0^2>108N$.

\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Count\\\midrule
$N$ & 4327\\
$D_0$ & 176\,326\\
Pairs with nonnegative integral quotient & 251\,214\,128\\
After square residue tests & 2\,195\,855\\
Exact square and parity & 6776\\
Coprime, both bases nonzero & 0\\
\bottomrule
\end{tabular}
\end{center}

This proves Theorem~\ref{t:cubes}. In particular it rules out primitive solutions of $x^3+y^3=z^k$ with $xyz\ne0$ for every $k\ge6$. We use \cite[Theorem 2]{CS} for $k=3,4,5$.

\section{The degree-twelve map on rational sums}\label{b:7}

Take $T=4$ and a primitive relation $A=B+C$ in nonzero integers, with $A$ 3-full and $B,C$ 4-full. Put $M=\max(|A|,|B|,|C|)$, $H=\log M$, and put
\[
 g=0.10009\quad\text{or}\quad g=0.10729\ \text{if }A\text{ is 4-full}.
\]
We prove
\begin{equation}\label{eb:10}
 g\log|A| < H/12+J_4(b,c')+\tfrac12\log6-0.3189.
\end{equation}
The only spectral input in these estimates is \eqref{eb:1}. In particular we allow losses $1/2$ at 2 and $1/4$ at 3. We give the details because changing the order profile or the local estimates can change the cutoff.

\textbf{Primes greater than three.} If $v(A)=u\ge3$, $t^4=1-A/C$. The four roots approach $1,-1,i,-i$ to order $u$, one each. Near $1,-1$ one of $U,1/U$ has order $u/3\ge1$ and zero weight suffices. Near $-i,i$ the fractional linear map takes $t$ to depth $u$ at $1,-1$, respectively. The targets are short and long, each on a quarter of the fiber. Tameness gives $c=u,d=u-1$. The following are lower bounds from \eqref{eb:2}.

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$(c,d)$ & short weight & long weight & short gain & long gain\\\midrule
$(3,2)$ & 1.36 & 1.04 & 0.81900 & 0.38214\\
$(4,3)$ & 1.87 & 1.42 & 1.15745 & 0.55925\\
$(1,1)$ & 0.48 & 0.37 & 0.30977 & 0.15530\\
\bottomrule
\end{tabular}
\end{center}

The sums of the two gains in each of the first two rows, divided by four, exceed $3\cdot0.10009$ and $4\cdot 0.10729$, respectively. The last row gives a mean increment greater than $0.11626$ per additional order. If $B$ or $C$ is divisible, choose $Z=t$ or $1/t$ integral of valuation at least one. Its first coefficient is integral, and the unit denominators in $U^3=\pm i(1+Z)/(1-Z)$ preserve the bound. If all are units the extensions are unramified. Thus no loss occurs at $p>3$.

\textbf{The place 2.} For $A$ odd, take $Z=t$ or $1/t$ with $v(Z)\ge1$. Since $Z^4$ is rational, $v(\partial\log Z)\ge-3$, hence $v(\partial Z)\ge-2$. The factor 2 in the differential of $(1+Z)/(1-Z)$ raises this to at least $-1$. Also $v(\partial i)\ge-1$ from $i^2=-1$. The cube root is a unit and 3 is invertible. Thus the coordinate of the mark has coefficient of valuation at least $-1$, giving $G_4\ge-1/2$.

For $u=v(A)\ge3$, the root $t_0=1+2z$ can be chosen over an unramified extension by solving
\[
 z+3z^2+4z^3+2z^4=-A/(8C).
\]
The reduction has derivative one. Choose residue zero for $u>3$ and a root different from 0 and 1 for $u=3$. Then $v(z)=u-3$. On $t=\pm t_0$ the logarithmic coefficients of $U$ and its inverse have valuation at least $-1$, since $U^3$ is $i$ times an unramified element. Here $\delta_v=1/3$. This half of the fiber gives at least $-1/6$ per point.

On $t=\epsilon i t_0$ with $\epsilon=\pm1$ we have $\delta_v=1/6$ and
\[
 U^3+\epsilon=-2z\,
                    \frac{i(1+z)-\epsilon z}{1+2z(1+z)}.
\]
The fraction is a unit. Its logarithmic coefficient and that of $-2z$ have valuation at least $-1$. As for \eqref{eb:6} at 2, factor the difference from the sign. The two other factors are units with integral first coefficients, since $v(\partial(U^3+\epsilon))\ge u-3\ge0$. The short and long quarters have $c=u-2,d=u-3$. Starting with zero weight at $u=3$ and adding the last row of the table gives mean net gain at least $0.11626(u-3)$. The shortfall from $gu$ is below $1/2$.

\textbf{The place 3.} Suppose $3\nmid A$. If $3\nmid BC$, then $t$ is unramified. If $3\mid BC$, $t$ or $1/t$ has order at least one in a tame field. In either case $U^3$ is a unit with integral first coefficient and does not reduce to 1. Indeed $U^3=1$ on reduction would require $t=-i$ there, impossible when $A$ is a unit. Thus $v(\partial U)\ge-1$. Equation \eqref{eb:4} gives net gain at least $-1/4$.

For $u=v(A)\ge3$, the four roots of $t^4=1-A/C$ again lift separately. Near $\pm1$, the integral one of $U,1/U$ has first coefficient of valuation at least $u/3-2\ge-1$. By \eqref{eb:4} this half of the fiber gives at least $-1/4$ per point. At $-i,i$ the depth of $U^3$ from the corresponding sign is $u$ and \eqref{eb:5} applies. At $u=3$ the short quarter uses $(c,d,w)=(3/2,1/2,1/2)$ and the long quarter uses $(5/2,3/2,3/4)$. Their gains are greater than $0.226$ and $0.2855$, respectively. The integrals before the flag charge are $3/8$ and $(3/4)\log2+3/8$. There is also a correction of $1/2$ on the short quarter. Thus the net gain at $u=3$ is at least
\[
 -1/8+(0.226+0.2855+1/2)/4>0.127 .
\]
Increase both $c,d$ by $u-3$ using the last row of the table. Since $3\cdot 0.10729-0.127<1/4$, the loss is at most $1/4$.

Summing the estimates in \eqref{eb:3} proves \eqref{eb:10}. If $|A|=M$, we have $b+c'=1$ and $J_4\le(7/12)\log2<0.405$. If $M/2\le|A|<M$, the other sizes normalized by $M$ are 1 and at most $1/2$. Hence $J_4\le(\log2)/2+\log(1+1/\sqrt2)/6<0.436$. Since $(\log6)/2-0.3189<0.577$, \eqref{eb:10} gives the following cutoffs.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Condition & Upper bound for $H$ & Cutoff\\\midrule
All 4-full, measure a largest term & $0.982/(0.10729-1/12)$ & $M<2^{60}$\\
Measured term 3-full and largest & $0.982/(0.10009-1/12)$ & $M<2^{85}$\\
Measured term 3-full and at least $M/2$ & $(1.013+0.10009\log2)/(0.10009-1/12)$ & $M<2^{94}$\\
\bottomrule
\end{tabular}
\end{center}

The logarithmic bounds in Sections~\ref{b:2} to~\ref{b:7} may be obtained by reducing arguments to $1\le t\le2$ by powers of two. With $y=(t-1)/(t+1)$, sum $2y^{2j+1}/(2j+1)$ for $0\le j<16$ and bound the absolute remainder by $2|y|^{33}/(33(1-y^2))$. For the square root use $1.41421356<\sqrt2<1.41421357$. The constant in \eqref{eb:1} is quoted from \cite[\S3.4]{OH}.

\section{The finite step for Beal}\label{b:8}

We now prove Theorem~\ref{t:beal}. If no prime divides all three bases, divisibility of two terms by a prime would imply divisibility of the third. We therefore have a primitive signed sum. Replace each exponent by a divisor equal to 4 or to an odd prime, raising the base accordingly. Such a divisor always exists. All signs remain on the terms. A unit base is allowed and stays a unit.

If at least two exponents are three, a change of signs and interchange of terms give $x^3+y^3=z^k$, with $z>0$ and the two cube bases signed. Section~\ref{b:5} settles this case.

If there is no exponent three, all terms are 4-full. By Section~\ref{b:7} their maximum is below $2^{60}$. This is the first finite case.

Suppose exactly one exponent is three. The following small signatures require attention.

\begin{itemize}
\item For $(3,4,5)$ make the fourth power positive and absorb signs into the odd powers. Apply \cite[Theorem 1.1]{SS}.
\item For $(3,4,4)$, Lucas proved that $h^4+\ell^4=x^3$ has no primitive solution with $h\ell x\ne0$. See the discussion of $n=4$ in \cite[Introduction, equation~(3)]{DM}. For a difference $h^4-\ell^4=x^3$ take $h>\ell>0$. If $h,\ell$ have opposite parity, $h+\ell,h-\ell,h^2+\ell^2$ are pairwise coprime and hence cubes $u^3,v^3,w^3$. Then $(u^2)^3+(v^2)^3=2w^3$, contradicting the theorem on three cubes in arithmetic progression \cite[Remark 1.7.1]{HS} since $u\ne v$. If both are odd, put $U=(h+\ell)/2,V=(h-\ell)/2$. Then $8UV(U^2+V^2)=x^3$. Since $U,V$ are coprime and of opposite parity, $U,V,U^2+V^2$ are pairwise coprime. Writing them as $u^3,v^3,w^3$ gives $(u^2)^3+(v^2)^3=w^3$, contrary to Fermat's theorem for exponent three.
\end{itemize}

In all other cases the two remaining powers have exponents at least 5 each, or one at least 7 and the other at least 4. If the cube has size at most $M/2$, use \eqref{eb:7} with these two powers as $B,C$. Otherwise use \eqref{eb:10} with the cube as $A$. In either case $M<2^{94}$. In particular, for $(3,4,p)$ with $p\ge7$ and a nonunit $p$th power, $2^p\le M<2^{94}$. 

\subsection{Exact enumeration}

For a cutoff $L$ let $\mathcal P_h(L)$ consist of 1 and the positive powers below $L$ with exponent 4 or an odd prime, restricted to exponents at least $h$. For the ranges below, exponents at least 94 cannot contribute with base greater than one. Use sets of values, keeping only one copy of each.

In the first case form $\mathcal P_4(2^{60})$ in increasing order. For each first summand move the second summand and the prospective sum monotonically, starting immediately above the first summand for the sum and at the first summand for the second. If the proposed sum is too small increase it, and if too large increase the second summand. At equality advance both. This cannot omit an equality because the values are strictly ordered.

For the second case take $H_*=\mathcal P_7(2^{94})$. For $h\in H_*$ and $v=a^r<2^{94}$, $r=4,5$, test $v+h$ and $|v-h|$ for membership among positive cubes below the cutoff. Also test both arguments for unordered pairs in $H_*$ and for unordered pairs of fifth powers. For the difference the residue tests may use $v-h$ since negatives of cubes are cubes. For any equality primitivity is equivalent to $\gcd(v,h)=1$.

For a fixed $h$ and sign the restriction on $a\bmod q$ is computed by enumerating all residues and retaining $a^r\pm h$ in the cube image. Use pairwise coprime moduli from $7,9,13,19,31$. Combine their residue lists by the Chinese remainder theorem and traverse every positive representative within the base bound, including positive multiples of the period for residue zero. Next test cube images modulo $37\cdot43\cdot61$ and $67\cdot73\cdot79$. Only an exact integer cube root comparison can accept a value. The pair of elements of $H_*$ uses the last two residue tests directly.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Case & Starting values or signed tests & Exact hits & Primitive hits\\\midrule
No exponent three & 37\,325 values & 122 & 0\\
Fourth powers with $H_*$ & 276\,912\,751\,786 tests & 61 & 0\\
Fifth powers with $H_*$ & 10\,653\,732\,298 tests & 17 & 0\\
Two elements of $H_*$ & 136\,223\,912 tests & 58 & 0\\
Two fifth powers & 208\,318\,759\,980 tests & 213 & 0\\
\bottomrule
\end{tabular}
\end{center}

These are counts of tests, allowing overlaps across rows. The supplement \texttt{powers.cpp} uses $|H_*|=11\,671$. For fourth powers the base bound is 11\,863\,283 and the combined period is 482\,391. The first set of residue tests reduces this row to 2\,430\,216\,186 possibilities and the last two to 4\,107\,433 exact cube tests. For fifth powers the respective base bound and period are 456\,419 and 15\,561. Arithmetic before taking a remainder uses unsigned integers of sufficient width. A sum is below $2^{95}$, the cube root search uses upper endpoint $2^{32}$ and the power generation multiplies only after a division test. All modular images are obtained by exhaustive loops. In the scan of the first case the index for the second summand never exceeds the index for the sum, because at equality of indices the sum of the two summands is strictly larger than the proposed sum. In Section~\ref{b:5} the square root endpoint $2^{45}$ suffices because $(4Q-S^2)/3\le4N<2^{86}$. These finite exclusions finish the proof. $\square$

% covers.tex
\section{Six rational targets and the height of a fiber}\label{s:cover}
For the two remaining problems we use all the roots of
\begin{equation}\label{e:fiber}
 F(U)=Y f(T)-X_1 g_0(T),\quad T=U^6,\quad y=X_1/Y,
 \quad \gcd(X_1,Y)=1,\quad y\ne0,1.
\end{equation}
Here $X_1,Y$ are signed integers. From here on $d=\deg_U F$, and $d_1$ denotes the lower bound on the valuation of the first coefficient.
We keep the row $P_U$, the metric and the two sets of three
rational targets from Section~\ref{b:3}. Write $D_1=2T-1$ and
$J=T(T-1)$. We use C7 when one endpoint is at least $7$-full.
\begin{center}\small
\begin{tabular}{@{}llllr@{}}
\toprule
Map & $f$ & $g_0$ & $f-g_0$ & $d$\\\midrule
P & $(T-1)(T-9)^3$ & $-64T^3$ & $(T^2+18T-27)^2$ &24\\
Q & $(16J+1)^3$ & $108J$ & $D_1^2(32J-1)^2$ &36\\
R & $4(T-1)$ & $T^2$ & $-(T-2)^2$ &12\\
Z & $16J$ & $D_1^4$ & $-(4J-1)^2$ &24\\
C7 & $1-T$ & $1$ & $-T$ &6\\
\bottomrule
\end{tabular}
\end{center}
The six points over $T=1$ are simple. They measure $X_1$ except
on Q, where they measure $Y$. Omitting just these points gives
the following lists of ramification indices. A superscript in
parentheses gives the number of centers.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Map & $y=0$ & $y=1$ & $y=\infty$\\\midrule
P & $3^{(6)}$ & $2^{(12)}$ & $6,18$\\
Q & $3^{(12)}$ & $2^{(18)}$ & $6,24$\\
R & $6$ & $2^{(6)}$ & $12$\\
Z & $6,12$ & $2^{(12)}$ & $4^{(6)}$\\
C7 & $\varnothing$ & $6$ & $6$\\
\bottomrule
\end{tabular}
\end{center}
These lists follow by factoring the three columns of polynomials,
including the orders at infinity, and composing with $U^6$.
In the order displayed the Wronskians $f'g_0-fg_0'$ are
\begin{gather*}
 -64T^2(T-9)^2(T^2+18T-27),\qquad
 108D_1(16J+1)^2(32J-1),\\
 -4T(T-2),\qquad -16D_1^3(D_1^2-2),\qquad -1.
\end{gather*}
In each case the leading coefficient and the discriminant of
the primitive squarefree part of $Tfg_0(f-g_0)$ have no prime
factor outside $2,3$. The same holds for the resultant of $f,g_0$
and their leading coefficients. Thus no two centers coalesce
at a prime $\ell\ge5$. These assertions
are also checked over $\Z$ in \texttt{audit.py}. In characteristic
zero all $d$ roots of
\eqref{e:fiber} are distinct, finite and nonzero.

\subsection{Summing before estimating}
We check nonrationality in each application. Take a common finite
Galois field for the roots and $\zeta$. Outside 3 the minimum
valuation of the two entries of the row is $\min(0,v(U))$.
At 3 add $\delta_v(U)=\min(1/2,v(1-U))$ for integral $U$
and zero otherwise. Put $\delta_v=0$ away from 3.
Write $c_F$ for the positive content of $F$ and $\mathfrak m(F)$
for its logarithmic Mahler measure. The sum over the roots of their
usual logarithmic heights is $\mathfrak m(F)-\log c_F$ by Gauss's
lemma applied to the irreducible factors. Every embedding permutes
the roots. Since the squared norm of the row is
$\sqrt3(1+|U|^2)$, we get the identity
\begin{align}
 &\sum_U h(P_U)+\log c_F+
 \sum_{\ell,v\mid\ell} n_v\sum_U\delta_v(U)\log\ell\notag\\
 &\quad=\mathfrak m(F)+\frac d4\log3+
 \frac12\sum_{U}\log\bigl(1+\min(|T|,|T|^{-1})^{1/3}\bigr).
 \label{e:sumheight}
\end{align}
Thus a bound $\mathfrak m(F)\le\log M+\log N$ introduces $\log M$
only once. We can always bound the last sum with its prefactor
by $(d/2)\log2$. For small gaps we will do better.

\subsection{First coefficients in a small local field}
For $t\ne0$ write $\mathcal L(t)=\partial t/t$. If an integral $t$
lies in a local field with absolute ramification index $e$, put
$h_\ell=1+v_\ell(e)$. Then
\begin{equation}\label{e:wild}
 v(\partial t)\ge\max\{1/e-h_\ell,\ v(t)-h_\ell\}.
\end{equation}
Indeed let $\pi$ be a uniformizer and $P$ its Eisenstein polynomial
over the maximal unramified subfield. The nonzero terms of $P'(\pi)$
have distinct fractional parts of their valuations. Its leading term
gives $v(P'(\pi))\le v_\ell(e)+(e-1)/e$. Differentiating $P(\pi)=0$
modulo integral error gives the first bound for $\pi$. Expanding in
the integral power basis proves the first bound for $t$. Separating
the uniformizer power and a unit proves the second. The field
used in this estimate need contain only the local coordinate,
even though the height comparison takes place in a common field.
We use the logarithmic product rule with compatible lifts and retain
the error term when dividing an additive relation by a nonunit.

At $\ell\ge5$ let the order of a branch value parameter
($y$, $y-1$ or $1/y$) be $m>0$. At a center of index $e_0$
the local equation is a unit times an $e_0$th power. The center is
defined over an unramified extension. Taking a root of the unit
there, after an unramified enlargement, gives $e_0$ tame roots
at depth $m/e_0$. Use a reciprocal parameter at infinity.
For the integral coordinate obtained by subtracting the center
the first coefficient has valuation at least $m/e_0-1$.
For an arbitrary integral chart this gives $\min(0,m/e_0-1)$.
The six simple points give the stronger data
\begin{equation}\label{e:standard}
 c=m,\qquad d_1=m-1
\end{equation}
by the determinant formula in Section~\ref{b:3}. When all three
branch parameters are units, all the roots are unramified.

\subsection{A variable order of measurement}\label{s:variable}
Use order $o(z)=1$ on $[1,L)$, increased to two on $[a,b)$,
and zero elsewhere. This includes the constant order two
when $a=1,b=L$. Put
\[
 R_* =1-1/L+1/a-1/b,\qquad \lambda=(1/a-1/b)/R_*,
\]
\[
 I_1(x)=\min(x/2,c-x/2),\qquad
 I_2(x)=\min(x,d_1,2c-x).
\]
Here $c\ge0$ and $d_1\le c$ are lower bounds for $v(s)$ and
$v(\partial s)$ in an integral chart. For each mark and place we
fix the same chart and the same weight $w\log\ell$ at all frequencies.
At positive weight the target has height $S=S_0$ or $S_1$. Including the correction at $3$, write
\[
 G_v(U)=\delta_v(U)+
 \frac{\int_1^L I_{o(z)}(wz)\,dz/z^2-Sw}{R_*}.
\]
For zero weight the choice of $S$ is immaterial. Suppose that the
right side of \eqref{e:sumheight} is at most $H+C_\infty$.
Then \cite[Lemma~2.4 and Theorem~3.3]{OH} gives
\begin{equation}\label{e:multi}
 \sum_{\ell,v\mid\ell}n_v\sum_U G_v(U)\log\ell+\log c_F
 \le H+C_\infty+d\Phi .
\end{equation}
Indeed, at each frequency we drop the kernel conditions at the
other frequencies to obtain the local lower bound. The target
heights are positive and only finitely many places receive positive
weight. Move the scalar contact term of \cite[(2.2)]{OH} to the
right and use the positive sign for the reflection term.
Summing the resulting inequalities over the nonrational marks gives
\eqref{e:multi}. At zero weight the term beyond $\delta_v$ equals
$\lambda\min(0,d_1)$. Decreasing $d_1$ by $u$ costs at most
$\lambda u$ at any weight. In particular the loss at an unmeasured
center above a good prime is at most $\lambda(e_0-m)_+$, where
$x_+=\max(x,0)$.

For reproducibility we specify the evaluation of $\Phi$.
Let $F_0(t)=t\log t$ with $F_0(0)=0$,
$\Gamma_0=\gamma+\log(2\pi)$, where $\gamma$ is Euler's constant.
Use the triples $(l,h,u)$ in
\[
 \mathcal I=\{(1/L,1/b,1),(1/b,1/a,2),(1/a,1,1)\},
\]
omitting intervals of length zero. By \cite[(2.2)--(2.4)]{OH}
an upper bound for $2R_*\Phi$ is the sum of the following terms.
In the last two lines take all ordered pairs, including the diagonal.
\begin{align*}
 &\sum_{\mathcal I}\tfrac12u^2
   [F_0(h)-F_0(l)-F_0(h-l)-(h-l)\Gamma_0]\\
 &-\sum_{h\le l'}\tfrac12uu'
   [F_0(h'-l)-F_0(l'-l)-F_0(h'-h)+F_0(l'-h)]\\
 &+\sum_{\mathcal I^2}\tfrac14uu'
   [F_0(h+h')-F_0(h+l')-F_0(l+h')+F_0(l+l')]\\
 &+\sum_{\mathcal I^2}uu'\sum_{\ell^j\le L}
   \log\ell\,\bigl[\min(h,h'/\ell^j)-\max(l,l'/\ell^j)\bigr]_+ .
\end{align*}
The inner sum runs over prime powers with $j\ge1$. The negative
cross term uses the same mark on distinct intervals.
To integrate over $[u,v)$ of constant order $j$, set $d_1=c$
temporarily if $j=1$. For $w>0$ clip $d_1/w,(2c-d_1)/w$ to
$[u,v]$, obtaining $e_1,e_2$. The integral on that interval is
\[
 \frac j2\{w\log(e_1/u)+d_1(1/e_1-1/e_2)
       +2c(1/e_2-1/v)-w\log(v/e_2)\}.
\]
These formulas also explain how the single interval estimate
is related to the bounds below.

% bounds.tex
\section{An effective bound for Pillai's equation}\label{s:pill}
\begin{proposition}\label{p:full}
Let $A_0,B_0\ge2$ be $q_0$-full and $p_0$-full, respectively.
Set $X=\max(A_0,B_0)$ and $K=|A_0-B_0|>0$. In each row of the
following table $X<2^iK^j$. Either endpoint may be the larger.
\begin{center}\normalfont\small
\begin{tabular}{@{}lrrrr@{\qquad\qquad}lrrrr@{}}
\toprule
Choice & $p_0$ & $q_0$ & $i$ & $j$ & Choice & $p_0$ & $q_0$ & $i$ & $j$\\\midrule
P1&2&3&160&44.63 &R7&2&7&68&10.57\\
P2&2&3&152&45.07 &R11&2&11&64&9.61\\
R5&2&5&99&15.74 &R17&2&17&64&9.21\\
  &&&& &C7&5&7&64&5.95\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

Write $g=\gcd(A_0,B_0)$, $A=A_0/g$, $B_1=B_0/g$, $C=A-B_1$,
$M=X/g$ and $H=\log M$. In \eqref{e:fiber} take $X_1=A$, $Y=C$.
For P assume $X>2^{100}K$ and for R and C7 assume $X>2^{64}K$.
The complementary ranges already satisfy the bounds. Thus
$|y|>2^{99}$ for P and $|y|>2^{63}$ otherwise. Rationality
of $P_U$ would require $|U|=1$. On $|T|=1$ the respective bounds
for $|f/g_0|$ are $2000/64$, $8$ and $2$, a contradiction.

\subsection{The infinite places}
In \eqref{e:multi} we may use
\[
 C_\infty=\log D+\varepsilon+\tfrac d4\log3,\qquad
 (D,\varepsilon)=(64,0.010),\ (1,0.007),\ (1,0.001)
\]
for P, R and C7. For P the maximum of $|F|$ on the unit circle is
at most $64M+2000|C|$. If $|T|\le1$, then
$|T|^3\le2000/(64|y|)$, and otherwise
$|T|^{-1}\le2000/(64|y|)$. Since $2^{-94}<1300^{-9}$ the excess
from the circle estimate and the last sum of \eqref{e:sumheight}
is at most $12/1300+(2000/64)2^{-99}<0.010$. Also $2\mid c_F$
if $2\mid C$. For R the circle bound is $M+8|C|$. The alternative
$|T|\ge1$ would give $|y|\le8$, so $|T|^2\le8/|y|<2^{-60}$
and the sum costs at most $6/1024$. For C7 we have
$F=-CU^6-B_1$ and $|T|=|1-y|>2^{60}$. The circle bound is $M+|C|$
and the sum costs at most $3/2^{20}$.

\subsection{Choice of orders and weights}
Take $c=1$, $d_1=1-1/q_0$ and the weights $w_0,w_1$ for the short
and long lines. Write $g_j^*$ for the resulting $G_v-\delta_v$
on a line of type $j$. The column $s$ bounds $3(g_0^*+g_1^*)$
from below. The last column bounds $\Phi$ from above.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Choice & $L$ & $a$ & $b$ & $w_0$ & $w_1$ & $\lambda$ & $s$ & $\Phi$\\\midrule
P1&5&1.5&3.5&0.402&0.265&$10/31$&1.15902&$-0.294$\\
P2&4.64&1.38&3.35&0.423&0.278&$228\,520/649\,213$&1.17183&$-0.3289$\\
R5&5&1.9&3.5&0.394&0.273&$40/173$&1.2079&$-0.2235$\\
R7, C7&5&2&3.5&0.39&0.277&$15/71$&1.2199&$-0.2021$\\
R11&5&2.1&3.85&0.379&0.288&$125/587$&1.2439&$-0.1962$\\
R17&5&2.2&3.8&0.379&0.288&$50/259$&1.2307&$-0.1841$\\
\bottomrule
\end{tabular}
\end{center}
The formulas in Section~\ref{s:variable} suffice for every entry.
After removing powers of two, for $1\le x\le2$ put $z=(x-1)/(x+1)$.
Use $2\sum_{i=0}^{20}z^{2i+1}/(2i+1)$ for the lower bound on
$\log x$ and add $2z^{43}/(43(1-z^2))$ for the upper bound.
For $\Gamma_0>2.414$ use $\gamma>H_{2000}-\log2000-1/2000$,
where $H_n$ is the harmonic sum, and $\pi>3.1415$.
The files \texttt{engine.py} and \texttt{bounds25.py} use rational
bounds throughout.

\subsection{A prime common to the endpoints}
Let $E_A,E_B,E_C$ be the three lists in Section~\ref{s:cover},
in the order $0,1,\infty$. Define
\begin{gather*}
 D_E(m)=\sum_{e\in E}(e-m)_+,\quad
 \alpha=\lambda D_{E_A}(q_0)/q_0,\quad
 \beta=\lambda D_{E_B}(p_0)/p_0,\\
 \Delta=s-1-\alpha-\beta,\qquad k_*=D_{E_C}(1).
\end{gather*}
Only R5 has $\alpha>0$, equal to $\lambda/5$, and only C7 has
$\beta>0$, also equal to $\lambda/5$. For P, R, C7 respectively
take $(k_*,k_g)=(22,36),(11,19.2),(5,15)$.
Put $h=v_\ell(g)$, $n=v_\ell(C)$ and $W_\ell=k_g$ if $h>0$,
$W_\ell=k_*$ if $h=0<n$, and $W_\ell=0$ otherwise. We prove
at every $v\mid\ell$
\begin{equation}\label{e:localP}
 (s-\alpha)v_\ell(A)-\beta v_\ell(B_1)
 -\sum_U G_v(U)-v_\ell(c_F)\le\lambda W_\ell+b_\ell .
\end{equation}
Here $b_\ell=0$ for $\ell\ge5$.

Indeed, at a good prime with $m=v_\ell(A)>0$, multiply the data
for $g_j^*$ by $m$. By \eqref{e:standard} the first coefficient
falls short by at most $(1-m/q_0)_+$ at each simple point.
The six points therefore contribute at least
\[
 sm-6\lambda(1-m/q_0)_+ .
\]
If $h=0$ the original lower bounds for positive orders of $A,B_1$
apply. Since $D_E(m)/m$ is nonincreasing, this proves
\eqref{e:localP} for these two terms. A divisor of $C$ costs at most
$\lambda D_{E_C}(n)$. If $h>0$, the reduced terms may have any
positive order $m$. For the three possible terms the respective
deficits are at most
\[
 \lambda\{6(1-m/q_0)_++D_{E_A}(m)\}-\alpha m,\quad
 \lambda D_{E_B}(m)-\beta m,\quad \lambda D_{E_C}(m).
\]
Each is at most $\lambda k_g$ by setting $m=1$. If all reduced
terms are units, zero weight suffices. In every row
\begin{equation}\label{e:common}
 \Delta>0,\qquad \lambda k_g+p_0\Delta\le p_0\lambda k_* .
\end{equation}
As $h>0$ implies $h\ge p_0$, this proves
$\lambda W_\ell+\Delta h\le\lambda k_*v_\ell(K)$ even at a
prime dividing both endpoints.

\subsection{The two exceptional primes}
We will prove \eqref{e:localP} with the following constants.
The first two columns bound $h_\ell$ in \eqref{e:wild}.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Map & $h_2$ & $h_3$ & $b_2$ & $b_3$\\\midrule
P&4&3&$24\lambda$&$24\lambda$\\
R&3&2&$36\lambda$&$18\lambda$\\
C7&2&2&$12\lambda$&$9\lambda$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $T$ has degree at most $4,2,1$ respectively.
Adjoining $\zeta$ is unramified at 2 and costs degree at most two
at 3. The remaining sixth root extension has degree dividing six.
At 3 when the integral one $U_*$ of $U,1/U$ does not reduce to
one we use \eqref{eb:4}.

Suppose $m=v_\ell(A)>0$. A local rational root $T=1+V$ exists
under the following conditions.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Map & At 2 & At 3\\\midrule
P & $m>6,\ v(V)=m-3$ & $m\ge1,\ v(V)=m$\\
R & $m>3,\ v(V)=m-2$ & $m\ge1,\ v(V)=m$\\
C7 & $m>2,\ v(V)=m$ & $m\ge1,\ v(V)=m$\\
\bottomrule
\end{tabular}
\end{center}
For P at 2 substitute $V=2^{m-3}u$ into
$V(V-8)^3=-64y(1+V)^3$. After division the reduction is linear
with unit constant and leading terms. For R use $4V=y(1+V)^2$
and for C7 use $V=-y$. At 3 the root is simple.

If $v(V)>2$, Hensel lifting gives a sixth root near one, with
the other roots obtained by multiplying by $\omega\in\mu_6$.
Then $v(U-\omega)=v(V)-1$. At 2 this is the contact. For R
at the endpoint $m=4$ write $T=1+4u$. Solving $z+z^2=u$ over
an unramified extension gives the square root $1+2z$,
and taking cube roots is unramified. The contact is one in this
case too. At 3 for $m\ge3$, division by the contents of the
two rows gives contacts $m-3/2$ and $m-1/2$ on the short and
long lines. The short lines also give $\delta_v=1/2$.
All the indicated extensions for these six roots are tame,
so $d_1=c-1$ is valid. At contact $m-u$ scale the data by
$m-u$. The deficit per point is at most
$\lambda(1-(m-u)/q_0)_+$. For $m\ge q_0$ this is bounded by
$\lambda u/m$. For $m<q_0$ allow also $\lambda(1-m/q_0)$.

\subsection{Map P at 2}
Put $t_0=v(V)$, $V=T-1$. When $v(y)\ge0$, $T$ is a unit.
For $m=v(y)$ from zero to six, the equation gives
$v(V)=v(V-8)=(6+m)/4$. Indeed the valuations are equal when
their minimum is less than three, and otherwise their weighted
sum is $6+m\le12$.

\emph{Orders one through six.}
Write $W=8/V$, so $y=-V^4(1-W)^3/(64(1+V)^3)$.
The coefficient of $\mathcal L(V)$ after logarithmic differentiation is
\[
 4+\frac{3W}{1-W}-\frac{3V}{1+V}
 =\frac{V^2+20V-8}{V(1-W)(1+V)} .
\]
Since $t_0>3/2$, the numerator has valuation three.
The remaining terms have valuation at least $-1$.
Thus $v(\mathcal L(V))\ge t_0-4$. For $m\le2$, $U^6=1+V$
gives $v(\partial U)\ge-1-(4-2t_0)_+$. For $m\ge3$ take the
sign giving $Z=\pm U^3-1$ of valuation $t_0-1$.
In $V=2Z(1+Z/2)$ the coefficient of $\mathcal L(Z)$ is
$2(1+Z)/(2+Z)$, a unit. Hence $v(\mathcal L(Z))\ge t_0-4$
and $v(\partial U)\ge\min(0,2t_0-5)$. At zero weight the
deficit is at most $12\lambda+3s$ for $m=3$ and $6s$ for
$4\le m\le6$, both at most $24\lambda$. For $m=1,2$ we have
$h>0$ and the bound $60\lambda$ suffices.

\emph{Order zero.}
Here $n_1=v(B_1)\ge1$ and $t_0=3/2$. Cancellation in the preceding
numerator requires a different computation. Use
\[
 R_0=V^2/8+5V/2-1,\qquad R_0^2=(1-y)T^3,\qquad v(R_0)=n_1/2 .
\]
Both $V^2/8$ and $5V/2$ are integral. Differentiate this expression
and compare it with
$\partial R_0=(R_0/2)(\mathcal L(1-y)+3\mathcal L(T))$.
In $\mathcal L(T)=(V/T)\mathcal L(V)$ allow an integral error.
The coefficient of $\mathcal L(V)$ is
\[
 V^2/4+5V/2-3R_0V/(2T).
\]
The three valuations are $1,1/2,1/2+n_1/2$. The remaining terms,
including the error multiplied by $R_0/2$, have valuation at least
$\min(-1,n_1/2-2)$. Thus $v(\partial V)\ge\min(0,n_1/2-1)$.
For $n_1\ge2$ we get $v(\partial U)\ge-1$. For $n_1=1$ we get
$-3/2$ and have $h>0$. These are within the asserted bounds.

\emph{Orders greater than six.}
At the six simple points $c=m-4\ge3$ costs at most $4s$
relative to $sm$. At each of the other three roots in $T$ write
$Z=T-9$. The unique root with $v(V)>3$ has already been counted,
so $v(Z)=1+m/3>3$. From
$y=-(8+Z)Z^3/(64(9+Z)^3)$, separating $8(1+Z/8)$, the
coefficient of $\mathcal L(Z)$ is
$3+Z/(8+Z)-3Z/(9+Z)$, a unit. Both $\mathcal L(Z)$ and
$\mathcal L(V)$ have valuation at least $-1$. Since $v(V)=3$,
the same factorization $V=2Z'(1+Z'/2)$ gives $v(\partial U)\ge0$.
These eighteen points incur no loss.

\emph{Poles of order $n$.}
If $v(y)=-n<0$ and $n<6$, then $t_0=(6-n)/4<3/2$. The
coefficient of $\mathcal L(V)$ has valuation $t_0$, giving
$v(\partial V)\ge-1$ and $v(\partial U)\ge-2$. For $n=6$ the
reduction $T^4+T^3+1$ is separable and $T$ is an unramified unit.
For $n>6$ the root $T$ is a nonunit. When $v(T)>0$ the coefficient
$T/(T-1)+3T/(T-9)-3$ is a unit. For $v(T)<0$ use the reciprocal
equation. In both cases $v(\mathcal L(T))\ge-1$ and
$v(\partial U_*)\ge-2$. The loss is at most $48\lambda$.
Since $2\mid c_F$, the net loss is at most
$48\lambda-1\le(24+22)\lambda$. The content is used only once.

\subsection{Map P at 3}
Write $y=(1-T)(1-9/T)^3/64$. Use \eqref{eb:4} whenever
$U_*$ does not reduce to one.

\emph{Positive order $m$.}
One root in $T$ is near one. The other three satisfy $T=9W$,
$v(W)=0$ and $v(W-1)=m/3$. Indeed $0<v(T)<2$ gives
$y\equiv1$, whereas $v(T)>2$ gives $v(y)<0$. If $m=1,2$,
then $h>0$. The first six roots have $h_3\le2$. For the others
$v(U)=1/3$ and $h_3\le3$. Thus the loss is at most
$12\lambda+39\lambda$. Adding $2s$ still gives at most $60\lambda$.

For $m\ge3$ put $Z=W-1$ and use $y=(1-9W)Z^3/(64W^3)$.
The coefficient $3-3Z/W-9Z/(1-9W)$ of $\mathcal L(Z)$ has
valuation one. Thus $v(\mathcal L(Z))\ge-2$ and
$v(\mathcal L(W))\ge\min(0,m/3-2)\ge-1$. Since $U^6=9W$,
$v(\mathcal L(U))\ge-2$. Equation \eqref{eb:4} gives a lower
bound of $-7/6$ for the first coefficient valuation. The loss
on eighteen roots is at most $21\lambda$. For the six simple
points put $u_0=3/2,u_1=1/2$. Including the content of the short
rows gives a total deficit of at most
\[
 21\lambda+3(u_0g_0^*+u_1g_1^*)+2\lambda-3/2\le24\lambda.
\]
Here $2\lambda$ bounds $3\lambda(u_0+u_1)/m$.
One can check the last inequality with upper bounds on $g_j^*$,
or apply rational lower bounds separately to $(m-u_j)g_j^*$
and use that three times their sum at unit scale is at least $s$.

\emph{The residue $y\equiv-1$.}
The sole unit root modulo three is $T=2$. It lifts to a rational
local unit and its six roots have $v(\partial U)\ge-1$, so
\eqref{eb:4} gives $-1/2$. At the other three $T=9W$ both $W$
and $W-1$ are units. The coefficient of $\mathcal L(W)$ is
$3/(W-1)-9W/(1-9W)$ of valuation one. Since $\mathcal L(y)$ is
integral, $v(\mathcal L(W))\ge-1$. The same $21\lambda$ for
eighteen points brings the total to $24\lambda$.

\emph{The residue $y\equiv1$.}
Put $n_1=v(B_1)$. If $n_1=1$, then $h>0$ and no $U$ reduces to
one. The coarse bound $60\lambda$ from \eqref{eb:4} suffices.
For $n_1\ge2$ all roots satisfy $v(T)=3/2$. In fact $t=v(T)>0$
and the identity for $f-g_0$ shows that $t<3/2$ gives $n_1=t$
and $t>3/2$ gives $n_1=6-3t$, both impossible.
The local field of $T$ has even ramification index at most four
and is tame, as is its extension by $\sqrt{27}$. With
$Z=T/\sqrt{27}$, the identity
$v(T^2+18T-27)=(n_1+9/2)/2$ gives
\[
 v(Z^2-1)\ge\min(n_1/2-3/4,1/2)\ge1/4.
\]
Subtracting the nearer sign and applying \eqref{e:wild} yields
$v(\partial Z)\ge-3/4$. Since $2\mathcal L(\sqrt{27})=3\mathcal
L(3)$ modulo integral error, $v(\mathcal L(T))\ge-3/4$.
Thus $v(U)=1/4$ and $v(\partial U)\ge-3/2$. Equation
\eqref{eb:4} gives $-1$, at a total cost of $24\lambda$.

\emph{Poles of order $n$.}
Near $1/T=0$ the function $1/y$ has a simple zero. One rational
local root has $v(T)=-n$, and the others have $v(T)=2+n/3$.
On six points $v(1/U)\ge1/6$ and $h_3\le2$. On eighteen points
$v(U)\ge7/18$ and $h_3\le3$. By \eqref{e:wild} and \eqref{eb:4}, the respective costs per point
in units of $\lambda$ are at most $2-1/6-1/2=4/3$ and
$3-7/18-1/2=19/9$. The total cost is therefore at most
\[
 (6\cdot4/3+18\cdot19/9)\lambda=46\lambda
 \le b_3+\lambda W_3,
\]
since $b_3=24\lambda$ and $W_3\ge22$.

\subsection{Maps R and C7}
At 2 zero weight alone costs at most $d h_2\lambda$.
If $m=v(A)$ is between one and three for R or one and two
for C7 then $h>0$ and $sm\le\lambda k_g$. For larger $m$ the
six simple points have contact $m-u$ with $u=3$ on R and $u=1$
on C7. The other root in $T$ for R is also rational locally,
so $h_2\le2$ there. The deficit is bounded by
\[
 2(d-6)\lambda+su+6\lambda u/m\le d h_2\lambda
\]
with the tabulated upper bound for $h_2$.
If $m<q_0$ we add $6\lambda(1-m/q_0)$ on the left, covered by
$\lambda k_g$ since $h>0$.

At 3, \eqref{eb:4} costs at most $(h_3-1/2)\lambda$ per point
unless $U$ reduces to one, which requires $3\mid A$.
For $m=1,2$ we have $h>0$. Even charging all six points an extra
$\lambda/2$ gives $2s+3\lambda\le k_g\lambda$.
For $m\ge3$ use contact $m-3/2$ on all six and include the
total content $3/2$. The required estimate is
\[
 (d-6)(h_3-1/2)\lambda+3s/2+3\lambda-3/2
 \le d(h_3-1/2)\lambda .
\]
For $m<q_0$ the extra $6\lambda(1-m/q_0)$ is again covered by
$\lambda k_g$. This proves \eqref{e:localP} at every place.

\subsection{Summation and the exponent of the gap}
Set $\eta=2^{-99}$ for P and $2^{-63}$ otherwise. We have
$\log A>H-\eta$ and $\log B_1\le H$. Summing \eqref{e:localP}
and applying \eqref{e:multi} gives
\begin{align*}
 \Delta H &< C_0+\lambda\sum_\ell W_\ell\log\ell,\\
 C_0&=\log D+\varepsilon+d(\tfrac14\log3+\Phi)
           +b_2\log2+b_3\log3+s\eta .
\end{align*}
Adding $\Delta\log g$ on both sides and using \eqref{e:common} yields
\begin{equation}\label{e:bound}
 \Delta\log X<C_0+\lambda k_*\log K .
\end{equation}
The first inequality retains extra information. If $\ell\ge5$
divides $C$ but does not divide $g$, one can replace $W_\ell$ by
$(6-n)_++(18-n)_+$ for P, $(12-n)_+$ for R or $(6-n)_+$ for C7.
In particular orders at least eighteen cost nothing in P at these primes.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Choice & $\Delta$ & Upper bound for $C_0/(\Delta\log2)$ &
 Upper bound for $\lambda k_*/\Delta$\\\midrule
P1&$7951/50\,000$&159.46&44.629\\
P2&$17\,183/100\,000$&151.16&45.068\\
R5&$279\,667/1\,730\,000$&97.84&15.733\\
R7&$2199/10\,000$&67.76&10.569\\
R11&$2439/10\,000$&61.96&9.605\\
R17&$2307/10\,000$&60.84&9.205\\
C7&$126\,129/710\,000$&34.78&5.947\\
\bottomrule
\end{tabular}
\end{center}
These upper bounds and the complementary ranges prove
Proposition~\ref{p:full}. If both powers are squares, adjacent
squares give $X\le(K+1)^2/4\le K^2$. Otherwise at least one
exponent is at least three. Apply P1 and P2 separately and take
the smaller upper bound. This proves \eqref{e:pillai}. The proof
does not assert that bound for two arbitrary $2$-full integers.

% descent.tex
\section{All gaps from one through 101}\label{s:finite}
Choose a prime divisor of each exponent and absorb the remaining
power into the base. Write $p\le q$ for the resulting exponents.
If $p=q$ and $w$ is the larger base then $K\ge w^{p-1}$.
One may stop as soon as the adjacent difference exceeds $101$.
Already $3^5-2^5>101$.

\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Exponents & Bound from Proposition~\ref{p:full} & Direct scan & Higher range\\\midrule
$(2,3)$ & P1, $X<2^{460}$ & cube base $\le2^{22}$ & quadratic\\
$(2,5),(3,5)$ & R5, $X<2^{220}$ & $X\le10^{36}$ & quadratic or cubic\\
$(2,7),(3,7)$ & R7, $X<2^{154}$ & $X\le10^{36}$ & quadratic or cubic\\
$(5,7)$ & C7, $X<10^{36}$ & full range & empty\\
$p<q,\ q\ge11$ & R11, $X<2^{160}$ & full range & empty\\
\bottomrule
\end{tabular}
\end{center}
For each $q$th power the program \texttt{finite/scan.cpp} uses
GMP integer roots and works in both directions to take every
$p$th power within $101$, including any beyond the nearest.
The first row covers $X\le2^{66}$ and can include a few larger
endpoints. For $q>160$ even base two exceeds the last bound.

\subsection{A quadratic descent for three exponents}
Fix $k=x^2-y^q$ with $1\le |k|\le101$, $q=3,5,7$ and write
$k=c^2d'$ with $c>0$ and $d'$ signed squarefree. For $d'\ne1$
put $L=\Q(\sqrt{d'})$, $t=1$ if $d'\equiv1\pmod4$ and zero
otherwise, $h'=1+t$, $\omega=(t+\sqrt{d'})/h'$. Then
$\mathcal O_L=\Z[\omega]$, $\omega^2=t\omega+\sigma$ with
$\sigma=(d'-t)/(h')^2$. Use either sign of $x$ in
\[
 \xi=x+c\sqrt{d'},\qquad N_{L/\Q}(\xi)=y^q .
\]
At an inert or ramified prime the ideal order is a multiple of
$q$, since the residue degree is prime to $q$. At a split prime
where both orders are positive the difference from the conjugate
shows that $\ell\mid2c$ and the smaller order is at most $v_\ell(2c)$.
For each $k$ there is at most one such split prime among the
divisors of $2c$, checked by counting the residue roots.

The sum of the two orders is a multiple of $q$. Let $j$ be the
smaller order reduced modulo $q$. Take $J=\mathcal O_L$ for zero
remainder, and otherwise
\[
 J=\mathfrak p^{q-j}\overline{\mathfrak p}^{\,j},
 \qquad 1\le j\le\min(v_\ell(2c),q-1),\qquad
 (\xi)J=\mathfrak a^q ,
\]
orienting $\mathfrak p$ toward the smaller order. Replacing $\xi$
by $-\bar\xi$ reverses the orientation. There is at most one
prime to orient.

Choose an integral ideal $I$ in the inverse class of $\mathfrak a$.
The Minkowski bounds for real and imaginary quadratic fields
are $\sqrt{|\Delta_L|}/2$ and $2\sqrt{|\Delta_L|}/\pi$.
Remove rational integer factors. Every primitive ideal of norm
$n$ then has the form
\[
 I=(n,\omega-r),\qquad r^2-tr-\sigma\equiv0\pmod n .
\]
Indeed stability of a Hermite basis $(a,0),(b,c_1)$ under
multiplication by $\omega$ implies $c_1\mid a,b$, hence $c_1=1$.
Enumerate all $n,r$ in the bound and identify two classes only
when $I\bar I'$ is principal. For a product use all products of
basis vectors and check that the gcd of the $2\times2$ minors
equals the product of the norms. Taking $(\beta)=\mathfrak a I$
and $(\eta)=JI^q$, and allowing for the unit, gives
\begin{equation}\label{e:quad}
 \beta=u+v\omega,\qquad \beta^q=\eta(x+c\sqrt{d'}),\qquad u,v\in\Z .
\end{equation}
This requires principality of $JI^q$ only. No class number
assumption is needed.

\subsection{Integer tests for generators}
For a real quadratic field find the fundamental unit
$\epsilon=(a+b\sqrt{d'})/2>1$ by testing $a^2-d'b^2=\pm4$
for increasing positive $b$, taking positive $a$ and negative
norm first at a tie. For a unit $\mu>1$ we have
$b\sqrt{d'}=\mu\mp1/\mu$. An inversion of the ordering in $b$
would require a difference of less than two on the left. This
is impossible for $d'\ge5$, and for $2,3$ the integer $b$ is even.
The tests terminate by integer square roots for every field used.

For an integral ideal of norm $N$ seek an element $\theta=a+b\omega$
in it with $|N_{L/\Q}\theta|=N$. Such an element generates it.
Set $T_1=2a+tb$, $S'=2b/h'$. For an imaginary field,
$T_1^2+(S')^2\le4N$. In the real case multiplication by a unit
gives $\sqrt N\le|\theta|<\epsilon\sqrt N$. On the part
$2^i\sqrt N\le|\theta|\le2^{i+1}\sqrt N$ put $z=4^i$ and
$w=\lfloor z\sqrt{d'}\rfloor$. Then
\[
 T_1^2+(zT_1-wS')^2\le34zN .
\]
Indeed $|T_1|,|S'|\le3\cdot2^i\sqrt N$ and
$|T_1-\sqrt{d'}S'|=2|\bar\theta|\le2^{1-i}\sqrt N$.
Apply Gauss reduction to obtain a basis $u_0,v_0$ of the transformed lattice and
put $a_0=\|u_0\|^2$, $e_0=u_0\cdot v_0$, $d_0=\det(u_0,v_0)$.
A vector $mu_0+nv_0$ has squared norm at most $R$ exactly when
\[
 (a_0m+e_0n)^2+d_0^2n^2\le a_0R .
\]
This enumerates all possibilities up to sign. Each integral
basis change has determinant $\pm1$.

In the real case multiply a generator by $\epsilon^j$ with
$|j|\le(q-1)/2$. Absorb signs into the odd power. The imaginary
unit group has order $2,4$ or $6$, so only $d'=-3,q=3$ requires
three representatives. The implementation is \texttt{square/ideals.py}.
For $d'=1$ factor $(x+c)(x-c)=y^q$. At each common prime the
smaller order is at most $v_\ell(2c)$. Transfer this smaller
order to the other factor to obtain a positive rational $R$ with
$|v_\ell(R)|\le v_\ell(2c)$ and
\[
 u^q=R(x+c),\qquad v^q=(x-c)/R.
\]
Changing the sign of $x$ and interchanging the factors permits
$R\ge1$, including equality.

\subsection{Reduction to lines and rectangles}\label{s:lines}
Put $T_*=|x|^{1/q}$. At each embedding take $\lambda_0^q=\eta$.
Use the signed real root at a real embedding and all $q$ roots
at a complex embedding. For the appropriate choice,
\[
 \beta=\operatorname{sgn}(x)\lambda_0(T_*+e),\qquad
 |e|\le22T_*^{1-q}.
\]
In fact $|c\sqrt{d'}|<11$ and $|x|>22$ in this range. The branch
of $(1+z)^{1/q}$ through one has derivative of absolute value at
most two on $|z|\le1/2$. For a real quadratic field use
$v=(\beta_+-\beta_-)/(\omega_+-\omega_-)$,
$u=(\beta_++\beta_-)/2-tv/2$. For an imaginary quadratic field
use $v=h'\Im\beta/\sqrt{|d'|}$ and $u=\Re\beta-tv/2$.
For $d'=1$ the diagonal coefficients are $R^{1/q},R^{-1/q}$.
These formulas define a real matrix $M_1$ by
\[
 \mathbf x=(u,v)^{\mathsf T}=\pm M_1(T_*e_*+\mathbf e).
\]
Here $e_*=(1,1)^{\mathsf T}$ in the real and split cases and
$(1,0)^{\mathsf T}$ in the imaginary case. Each component of
$\mathbf e$ obeys the preceding bound.

On $2^l\le T_*\le2^b$ every integer row $f$ satisfies
\begin{equation}\label{e:line}
 |f\mathbf x|\le B_f=2^b|fM_1e_*|+
 22\cdot2^{(1-q)l}\|fM_1\|_1 .
\end{equation}
Use approximate coefficients to find two rows $f,g_1$ by Gauss
reduction. Check determinant $\pm1$ and verify \eqref{e:line}
by outward interval arithmetic. If one bound is less than one,
the integer vector lies in the kernel, so only its primitive
direction is needed. Otherwise bisect as needed and enumerate
all $|i|\le\lfloor B_f\rfloor$, $|j|\le\lfloor B_{g_1}\rfloor$
in the remaining rectangles. Invert the basis change and identify
opposite signs.

For a nonzero direction write
$(u+v\omega)^q\bar\eta=a+b_1\omega$. Necessarily $b_1\ne0$
and \eqref{e:quad} gives $x=c(h'a+tb_1)/b_1$. In the split case
take $a=u^q/R$, $b_1=v^qR$ and $x=c(a+b_1)/(a-b_1)$ with nonzero
denominator. The common multiplier cancels. For each integral
$|x|\ge2$ above the direct range check by integer roots that
$x^2-k$ is a $q$th power of an integer at least two.

Real roots are enclosed by integer roots. At a complex embedding
verify disjoint disks of dyadic centers $z$ and radii $r$ using
\begin{equation}\label{e:disk}
 q|z|^{q-1}r>|z^q-\eta|+
       \sum_{i=2}^q\binom qi|z|^{q-i}r^i .
\end{equation}
Rouch\'e's theorem certifies one root per disk. The approximations
used to locate centers do not exclude candidates.

\begin{center}\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$q$ & Equations & Directions & $(l,b)$ & Intervals & Lines & Rectangles & Nonzero pairs\\\midrule
3&525&833&$(10,77)$&4605&2287&432&6103\\
5&712&1268&$(11,22)$&1268&1268&0&0\\
7&917&1733&$(8,11)$&1733&1733&0&0\\
\bottomrule
\end{tabular}
\end{center}
Each row covers $202$ signed gaps. Put $X_{\rm direct}=2^{66}$ for $q=3$ and $10^{36}$ otherwise. The interval counts include
parents before bisection. The starting endpoints satisfy
$2^{2ql}\le X_{\rm direct}-101$. At the upper end, $2qb$ is
$462,220,154$, respectively. The strict bounds on $X$ therefore
give $X<2^{2qb}$ in all three rows. No further solution occurs.
As a check, \texttt{square/known.py} recovers all $159$ direct
representations for $q=3,5,7,11,13$ in \eqref{e:quad} or the
split formula.

\subsection{Cubes against fifth and seventh powers}
Let $|u^3-v^q|=K$ and $X>10^{36}$. We have $v<2^{H_0}$ with
$H_0=44,22$ for $q=5,7$, respectively. Write $K=c^3m$ with
$m$ cube-free. First take $m>1$. Let $\alpha=\sqrt[3]m$,
$L=\Q(\alpha)$, and choose the sign of $\xi=u\pm c\alpha$
so that $N\xi=v^q$.

For $\ell\nmid3cm$ only the degree-one prime specifying
$\alpha$ modulo $\ell$ by $u,c$ can divide $\xi$.
Its order is a multiple of $q$. The same conclusion holds by
total ramification when $\ell\mid m$, and at $3\nmid m$
when $m\not\equiv\pm1\pmod9$ by an Eisenstein translate.

When $m\equiv\pm1\pmod9$ one has $(3)=P_1P_2^2$ with both
residue degrees one. If $3\mid v$, then $v_{P_2}(\xi)=1$.
Indeed $m$ is a cube in $\Q_3$ and in the ramified component
$\alpha$ is a local rational cube root times $\zeta$ or $\zeta^2$.
The order of $1-\zeta$ is one and rational orders are even.
If $2\mid c$ and $m$ is odd then $v_2(c)=1$ and $(2)=P_1P_2$
with residue degrees one and two. When $2\mid v$, $u$ is even
and $\alpha$ modulo $P_2$ lies outside the prime field, so
$v_{P_2}(\xi)=1$. The two exceptions do not occur together in
this range. If $3\mid c$ then $m=2$ or $3$, outside the exceptions.

Write $m=ab^2$ with coprime squarefree $a,b$. By
\cite[Lemma~2.1]{Harron} an integral basis is
$1,\alpha,\alpha^2/b$ and the discriminant is $-27a^2b^2$
in the ordinary case. When $m\equiv\pm1\pmod9$ replace the
middle element by $(1\pm\alpha+\alpha^2)/3$ with the matching
sign, and use $-3a^2b^2$. The Minkowski bound is
$8\sqrt{|\Delta_L|}/(9\pi)$. Take primes up to
$\lceil3ab/2\rceil$ or $\lceil ab/2\rceil$ respectively, always
including primes through five.

In the class group modulo $q$ inert primes contribute nothing,
and totally ramified primes have class of order dividing three.
Eliminate one column per remaining prime using its rational
principal ideal. For splitting $(1,2)$ use the difference of
orders, for complete splitting subtract the last order from the
first two, and in the exceptional case at three use
$v_{P_2}-2v_{P_1}$. For the supplied relations check the norm
support and recover each valuation by Hensel lifting and the
norm. The principal rows span all columns modulo both five and
seven. Thus the finite class group has no $q$-torsion.

The unit rank is one and the roots of unity are $\pm1$.
Choose a unit of norm one $\epsilon$ detected as a non-$q$th power
at a degree-one prime. It generates the units modulo $q$th powers.
If an exceptional prime divides $v$, take an algebraic integer
$z$ of norm supported at that prime and put $\delta=z^3/Nz$.
Check $q\nmid v_{P_2}(\delta)$ and take
$s v_{P_2}(\delta)\equiv-1\pmod q$. The norm relation also
corrects the order at $P_1$. Otherwise take $s=0$.
The ideal of $\delta^s\xi$ is a $q$th power, whose ideal root
is principal by the class group calculation. Adjusting by units gives
\[
 \gamma^q=\eta\xi,\qquad \eta=\epsilon^j\delta^s,\qquad
 |j|,|s|\le(q-1)/2 .
\]
To have $D_0\gamma\in\Z[\alpha]$, start $D_0$ at $b$ or $3b$
respectively. At each exceptional $\ell$ multiply by $\ell$ to
the power $\max(0,\max_{P\mid\ell}\lceil-sv_P(\delta)/(qe_P)\rceil)$,
where $e_P$ is the ramification index.

\subsection{The cubic directions}
Let $T=u^{1/q}$ and choose the positive real $\rho_0^q=\eta_0$
and all complex $\rho_1^q=\eta_1$ at the two inequivalent
embeddings. Since $c\alpha<5$, the appropriate choice satisfies
$\gamma_i/\rho_i=T+e_i$ with $|e_i|\le10T^{1-q}$. For
$D_0\gamma=\sum_{h=0}^2X_h\alpha^h$ we have
\[
 X_h=\frac{D_0}{3\alpha^h}
       \{\gamma_0+2\Re(\zeta^{-h}\gamma_1)\}.
\]
Thus $\mathbf X=M_1((T,T,0)^{\mathsf T}+\mathbf e)$, incorporating
$\rho_i$ into $M_1$, with $\mathbf e=(e_0,\Re e_1,\Im e_1)^{\mathsf T}$.
Apply \eqref{e:line} with $e_*=(1,1,0)^{\mathsf T}$ and constant
ten in place of $22$. Three independent annihilating rows exclude
a nonzero vector. For two, take their cross product, undo the
unimodular transformations and make the direction primitive.
For the corresponding field element $w$, write
$w^q/\eta=z_0+z_1\alpha+z_2\alpha^2$. We need $z_2=0$,
$z_1\ne0$ and $u=c|z_0/z_1|$. The final candidates already
satisfy $u^3+K\le10^{36}$.

For $m=1$ factor $u^3-(\pm c)^3$ in $\Z[\zeta]$. In
$u\pm c\zeta$ only primes above $3c$ can have orders not divisible
by $q$. Since $c=1,2,3,4$, these are $2$ and $1-\zeta$.
Subtracting the conjugate bounds the orders by $v_2(c)$ and
$1+2v_3(c)$. The unit group has order six, prime to $q$.
Enumerate these two orders, remove the corresponding factors
and apply the same interval test in dimension two.

For $q=5,7$ start at $2^7,2^5$ respectively and end at
$2^{\lceil H_0/3\rceil+1}$. These bounds contain $T$ since
$10^{36}-101<u^3<2^{qH_0}+101$. Use outward rounding and
\eqref{e:disk} for disjoint disks. A real center and a disk in the
right half-plane with a unique root also certify the positive real root.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$q$ & Gaps & Directions & Intervals including parents & Additional solutions\\\midrule
5&101&3130&3142&0\\
7&101&6090&6090&0\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Recovery of all representations}
The direct scan gives $108$ and $6$ representations at $(2,2)$
and $(3,3)$ respectively. The counts for distinct prime exponents are
\[
\begin{array}{c|rrrrrrr}
p\backslash q&3&5&7&11&13&17&\ge19\\\hline
2&113&28&13&3&2&1&0\\
3& &7&5&0&0&0&0\\
5& & &1&0&0&0&0\\
\ge7& & & &0&0&0&0
\end{array}
\]
The $287$ representations give $265$ pairs after identification by
value. For each endpoint $n$ test every exponent from two through
$\lfloor\log_2 n\rfloor$ by exact integer roots. Taking the product
of the two lists gives $372$ representations. There are $171$ distinct
endpoints, $120$ pairs consecutive among perfect powers, and $472$
triples of span at most $101$. Any intermediate power must itself
occur with an endpoint in the list. The missing gaps are
\[
 6,14,34,42,50,58,62,66,70,78,82,86,90 .
\]
The appendix and \texttt{finite/check.py} give the complete table
and its verification.

At $K=1$ only $9-8$ occurs. For $2\le K\le101$ the maximum
endpoint is below $2^{39}$. For $K\ge102$ use P2 and
$2^{152}<102^{68-45.07}$. This gives $X<K^{68}$.
For $K>10^7$ use P1 and $2^{160}<(10^7)^{52-44.63}$ to get
$X<K^{52}$. In the remaining interval $102\le K\le10^7$,
R5 and $2^{99}<102^{52-15.74}$ suffice if either exponent
is at least five. Among the exponents $2,3,4$, adjacent differences
settle two squares or two cubes. For $|x^2-u^3|=K$, if
$\sqrt u\le K$ then $u\le10^{14}$. If $\sqrt u>K$ the twenty
entries in Bennett and Ghadermarzi \cite[\S5, Table~5]{BG} all
have $u<10^{16}$. Thus $X<10^{48}+10^7<102^{52}$.
Only this last strengthening uses that external table.
This proves Theorem~\ref{t:pillai}.\hfill$\square$

% reduce.tex
\section{Reduction of the signatures}\label{s:reduce}
A signature in parentheses will specify the three exponents up to
permutation. A displayed equation fixes the positions
of the terms. Replacing an exponent $n$ by a divisor $e\ge2$ replaces
its base $x$ by $x^{n/e}$. This preserves all three values and can
only increase the product of the bases. In returning from a smaller
signature we retain a value $m>1$ at exponent $n$ precisely when
$n\mid\gcd_{q\mid m}v_q(m)$, where $q$ runs over primes.

\begin{lemma}\label{l:reduction}
A triple satisfying \eqref{e:hyp} outside Table~\ref{tab:ten} has nonunit bases. By reducing
its given exponents to divisors, we reach at least one of
\begin{align*}
 \mathrm{I}\quad &(2,3,p),\qquad p\ge31\text{ prime},\\
 \mathrm{II}\quad &(2,j,k),\qquad j,k\text{ prime},\qquad
 5\le j\le k,\quad k\ge11 .
\end{align*}
In particular the product of the new bases is a multiple of the old one.
If the given signature is $(2,3,n)$, we reach type~$\mathrm{I}$.
\end{lemma}
\begin{proof}
A unit term forces consecutive powers. Mih\u{a}ilescu's theorem
\cite{Mih} gives $8,9$, and hyperbolicity requires the exponent
on one to exceed six. If all three exponents are at least three,
Theorem~\ref{t:beal} contradicts primitivity. We therefore take one
exponent equal to two.

\emph{A square and a cube.}
Every $n\ge7$ is divisible by one of $6,7,8,9,10,15,25$ or by a
prime at least $11$. Indeed, after excluding primes at least seven,
a multiple of five is either five or divisible by $10,15$ or $25$.
An integer supported on two and three alone is covered by $6,8,9$.
For the divisor six the signs in $x^2=\pm y^3\pm z^6$ give
$Y^2=X^3\pm1$ after division by $z^6$. The affine rational points
on the plus curve are $(-1,0),(0,\pm1),(2,\pm3)$, and on the
minus curve only $(1,0)$ \cite{Mordell} (see also \cite[Proposition~6]{BCDY}). An integral first
coordinate is impossible for $|z|>1$ and $(y,z)=1$.

For the remaining divisors the following are the results used.
Odd powers absorb signs, so both signs of the odd bases are allowed.
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l@{\quad}p{.80\linewidth}@{}}
\toprule
Divisor & Classification used\\
\midrule
$7$ & Poonen, Schaefer and Stoll \cite{PSS}.\\
$8$ & Bruin on $x^8+y^3=z^2$ \cite{Bruin03} and $x^2+y^8=z^3$
\cite{Bruin}, giving the terms $43^8$ and $33^8$, respectively.\\
$9$ & Bruin \cite{Bruin05}.\\
$10$ & Brown and Siksek on $x^2+y^3=z^{10}$ \cite{Brown,Sik13}
and Dahmen on $x^2+y^{10}=z^3$ \cite{Dahmen,Dahmen11}.\\
$15$ & Siksek and Stoll \cite{SS15}.\\
$25$ & Jaswal \cite[Theorems C and 11.6]{J23n},
including the corrected reduction of Freitas and Stoll \cite{FS}.\\
$11,17,19$ & Jaswal \cite[Theorem A]{J23n}.\\
$13,23,29$ & Jaswal \cite[Theorems B and D]{J23n} and the
Dedekind zeta theorem \cite{ERH}.\\
\bottomrule
\end{tabular}
\end{center}
In the last row, the zero statement needed in the class group
computations follows from OpenAI's result for number fields
\cite[Theorem~1.1]{ERH}. In detail, for exponent $23$ the
three fields of degree $24$ must have class numbers prime to $11$.
For $29$ the five fields of degree $30$ require coprimality with $7$,
and for $13$ the four fields of degree $56$ require coprimality with
$3$. We use the class group computations in \cite{J23n} with this
zero statement for the relevant fields. For $25$ we use both the local correction and the
determination of $D_0(\Q)$ in \cite[Lemma 11.3 and Proposition 11.4]{J23n}.
The classified primitive values give only entries of
Table~\ref{tab:ten} in the hyperbolic range. A remaining prime gives
type~$\mathrm{I}$.

\emph{Other signatures containing two as an exponent.}
Suppose the other two exponents are at least four. If each is
divisible by four or six, use $(2,4,4)$ by the classical descent
\cite[Proposition 6]{BCDY}, $(2,4,6)$ by Bruin \cite{Bruin}, or
$(2,6,6)$ by the preceding calculation for $(2,3,6)$.
If just one is divisible by four or six, the other has a divisor
$n$ equal to $9$ or a prime at least $5$. Moving the odd power to the
appropriate side, with its sign, gives the four equations
\[
\begin{array}{ll}
 x^2+y^4=z^n & \text{Ellenberg, Bennett et al.\ and Bruin \cite{Ellenberg,BEN,Bruin03}},\\
 x^2+y^n=z^4 & \text{Bruin \cite{Bruin03} and the argument below \cite{BS,Cohen,Moore}},\\
 x^2+y^6=z^n & \text{Bennett and Chen \cite{BC}},\\
 x^2+y^n=z^6 & \text{Bennett et al.\ \cite{BCDY}}.
\end{array}
\]
The nonunit rows that occur here have terms $2^5,7^2,3^4$ or
$3^5,11^4,122^2$.

We detail the second equation, following Bennett's argument
recorded by Moore \cite{Moore}. Bruin treats $n=5$. For $n\ge7$
factor $(z^2-x)(z^2+x)=y^n$. If $y$ is odd, the factors are coprime
signed $n$th powers. Their sum is $2z^2$, contrary to
\cite[Theorem~1.1, $C=2$]{BS}. If $y$ is even, then $x,z$ are odd.
The two factors have gcd $2$, and one has valuation exactly one
at $2$. In some order they are $2u^n,2^{n-1}v^n$, giving
$z^2=u^n+2^{n-2}v^n$ with $u,v,z$ pairwise coprime.
If $|uv|=1$, then $z^2=2^{n-2}\pm1$, impossible by
Mih\u{a}ilescu's theorem since $n-2\ge5$. For prime $n\ge7$
apply \cite[Theorem~1.2, $C=1$]{BS}.

It remains to consider even $y$ and $n=9$. Apply Cohen's
parametrizations \cite[\S14.4.1, Case~2]{Cohen} to
$x^2-z^4=(-y^3)^3$. In the last two families the third coordinate $-y^3$
is twice an odd integer, since the parameters have opposite parity.
But $8\mid y^3$, so the first family gives
\[
 (y/2)^3=st(s^3-16t^3)(s^3+2t^3),\qquad
 (s,t)=1,\quad 2\nmid s,\quad 3\nmid(s-t).
\]
The last two factors are odd and coprime to $st$, since $s$ is
odd and $(s,t)=1$. Their difference is $18t^3$ and neither
is divisible by $3$. The four factors are therefore pairwise coprime. Thus each is a signed cube. Write $s^3+2t^3=r^3$.
The primitive relation $r^3+(-s)^3=2t^3$ forces $r=-s=t=\pm1$
by \cite[Remark~1.7.1]{HS}. Then $s^3-16t^3=-17t^3$ is not a cube.

If neither exponent has a divisor four or six, each either has
a prime divisor at least five or is a power of three at least nine.
In the latter case reduce to a cube if its partner is at least
seven. For partner five use $(2,5,9)$ \cite{J259}.
Otherwise choose one prime at least five on each side.
For equal primes use \cite[Main Theorem, part~2]{DM} and \cite{Poonen}.
For $(2,5,7)$, Putz \cite[Theorem~4.33]{Putz} identifies the
octic algebra of any solution with the field $L_8$. Jaswal
\cite[Theorem~1.1]{J257} excludes that field, giving precisely
\cite[Theorem~1.2]{J257}. All remaining pairs give type~$\mathrm{II}$.
\end{proof}

We rely on the cited field enumeration and class group calculations.
The supplement does not repeat them.

% triangles.tex
\section{A square and two powers of exponents at least five and eleven}
\label{s:triangle}
\begin{proposition}\label{p:mix}
There are no solutions in integers to
\begin{equation}\label{e:mixed}
 A+x^2=C,\qquad |A|=a^j,\quad |C|=c^k,\quad
 \gcd(A,C)=1,\quad a,c,|x|>1,\quad j\ge5,\ k\ge11 .
\end{equation}
The powers $A,C$ may have either sign. The exponents need not be
prime or ordered.
\end{proposition}

Put $M=\max(|A|,|C|,x^2)$ and $H=\log M$. Use R with
$(X_1,Y)=(A,C)$ if $|A|\ge|C|$, and Z with
$(X_1,Y)=(C,A)$ otherwise. In either case $|X_1|\ge M/2$.
The identity underlying Z is
\[
 y=4(D_1^2-1)/D_1^4,\qquad 1-y=(2/D_1^2-1)^2.
\]
It places all centers above the square at index two and the poles
at index four, strictly below the minimum order of $A$.

\subsection{Nonrationality and the height sum}
Rationality of $P_U$ would give $\bar U=1/U$ and hence
$f(T)g_0(1/T)-g_0(T)f(1/T)=0$. Clear denominators and eliminate
$T$ against $f(T)-yg_0(T)$. Up to nonzero constant factors the
resultants for R and Z are respectively
\[
 y(y-4)^2(y+8),\qquad y(9y+16)^2(81y-256)^2(81y-32).
\]
For R the reduced denominator is $|C|>1$. For Z the absolute
reduced numerator is $|C|\ge2^{11}$. Both contradict the displayed
possibilities. The coefficient bounds for $F/M$ in ascending
order, omitting zero coefficients, are $(4,4,1)$ and
$(1,24,40,32,16)$. Jensen's inequality and Parseval's identity
bound $\mathfrak m(F)$ by the logarithm of the Euclidean coefficient
norm. Since the sums of squares are $33<6^2$ and $3457<59^2$,
use $N_R=6$, $N_Z=59$ in
\[
 C_\infty=\log N+dS_1 .
\]
We retain $\delta_v$ on the left of \eqref{e:multi}.

\subsection{Two frequencies at zero weight}
Take order two on $[1,4)$, so $R_*=3/2$, $\lambda=1/2$ and $\Phi=K_+(4)/2$.
The scalar and reflection calculation in \cite[\S4]{OB} gives
\[
 18\Phi=69\log2-7\log3-15\log5-9(\gamma+\log(2\pi)),
 \qquad \Phi<-0.31891 .
\]
We use Theorem~3.3 of \cite{OH} before separating the frequencies.
At a point of zero weight where $v(\partial s)\ge-\ell_0$,
$\ell_0\ge0$, the separate estimates cost $\ell_0/2$.
For a prime $q=2,3$ pair the lower frequencies $1\le z<4/q$
with $qz$. These intervals are disjoint, and the measure $dz/z^2$
of the lower interval is $1-q/4$. By the two-frequency comparison
\cite[\S4, Two frequencies, part~(ii)]{OB} the lower bound for the combined
integrand improves from $-(1+1/q)\ell_0$ to
$\min(0,(2-(q+1)\ell_0)/q)$. The right side of
\eqref{e:multi} is unchanged. This is the zero weight calculation
for the $X$ profile in \cite[\S5, Zero weight]{OB}. Thus a valid cost is
\begin{equation}\label{e:zero}
 O_q(\ell_0)=\frac{\ell_0}2-
       \frac23(1-q/4)\frac{\min(2,(q+1)\ell_0)}q .
\end{equation}
For example $O_2(7/3)=5/6$ and $O_3(1/2)=5/36$.
We use this improvement only on points at zero weight.

For $m=v(X_1)\ge m_0$ take \eqref{e:standard} and $w=mw_*$.
Writing $d_*=1-1/m_0$, we have $m-1\ge m d_*$. The breakpoints
$d_*/w_*$ and $(2-d_*)/w_*$ lie in $[1,4]$ for the following
weights. Integration bounds $(G_v-\delta_v)/m$ below by
\[
 F_*(w_*,S)=\frac23\left[
 w_*\left(\log\frac{d_*(2-d_*)}{4w_*^2}-S\right)+2w_*-\frac12\right].
\]
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Map&$m_0$&Short $w_*$&Long $w_*$&Lower bound for $3(F_{*,0}+F_{*,1})$&$r$\\\midrule
R&5&0.472&0.359&1.326750&1.326\\
Z&11&0.480&0.365&1.381291&1.381\\
\bottomrule
\end{tabular}
\end{center}
The six points contribute at least $rm$. If $c=m-b>0$ and
$d_1=m-b-1$, take $w=(m-b)w_*$. Scaling $(m,m-1)$ by
$1-b/m$ gives second entry $m-b-1+b/m$. The shortfall of $b/m$
costs at most $b/(2m)$ per root. Hence the deficit from $rm$
is at most
\begin{equation}\label{e:deficit}
 J(r,b,m_0)=br+3b/m_0 .
\end{equation}

At good primes each other center costs at most $(e_0-m)_+/2$
for order $m$ on its branch. The square costs nothing. On R the
index six over $A$ costs at most $\log|A|/10$ after summation.
The index twelve over $C$ costs at most $\log|C|/22$ on either map.
On Z the other indices over $C$ and $A$ cost nothing. Write
$\epsilon_R=1/10+1/22$ and $\epsilon_Z=1/22$ for the resulting
coefficients of $H$.

\subsection{Exceptional primes dividing the measured term}
For $q=2,3$ let $m=v(X_1)>0$. Put $T=1+\delta$. The equations
$4\delta=y(1+\delta)^2$ on R and
$16\delta(1+\delta)=y(1+2\delta)^4$ on Z yield
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Map & $v_2(\delta)$ & $v_3(\delta)$ & $b$ at 2 & $b$ at 3\\\midrule
R & $m-2$ & $m$ &3&$3/2$\\
Z & $m-4$ & $m$ &5&$3/2$\\
\bottomrule
\end{tabular}
\end{center}
Indeed substitute $\delta=q^t u$ for the indicated depth $t$
and divide out the common power. The reduction is linear with
unit leading coefficient. Since $t>2v(6)$ the sixth roots are
a root near one in $\Q_q$ and its multiples by $\mu_6$, at
distance of valuation $t-v(6)$ from the targets. The determinant
calculation gives contact at least $m-b$. At 3 normalization
subtracts at most one from the order of the determinant and the
three short rows give total $\delta_v$ equal to $3/2$.
These six points are tame, so \eqref{e:deficit} applies.

Use weight zero on the remaining roots. The entries for $h_q$ are
upper bounds. The entries for $\ell_0$ guarantee
$v(\partial s)\ge-\ell_0$. Put $V=1/U$.
\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Map & $W$ & Count & $(v(W),h_2)$ & $\ell_0$ at 2 &
 $(v(W),h_3)$ & $\ell_0$ at 3\\\midrule
R & $V$ &6&$((m-2)/6,2)$&$3/2$&$(m/6,2)$&$2/3$\\
Z & $U$ &6&$((m-4)/6,2)$&$5/6$&$(m/6,2)$&$1/2$\\
Z & $V$ &12&$(m/12,3)$&$25/12$&$(m/12,2)$&$7/12$\\
\bottomrule
\end{tabular}
\end{center}
For R the other root in $T$ is rational locally, and the product
of the two is $4/y$. For Z the symmetry $T\mapsto1-T$ gives a
rational local root near zero. The remaining two roots have sum
one and product of valuation $-m$, because the product of all
four is $1/16$ and the first two contribute $m-v(16)$. Thus both
remaining valuations equal $-m/2$. Adjoin $\mu_6$ and then a sixth
root in degree dividing six. Now use \eqref{e:wild}, the integral
chart at 2 and \eqref{eb:4} at 3 with $m\ge5$ or $m\ge11$.

\subsection{Exceptional primes not dividing the measured term}
Use zero weight throughout. The required $\ell_0$ per point is
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Map&$2\mid Y$&$2\nmid X_1Y$&$3\mid Y$&$3\nmid X_1Y$\\\midrule
R&$23/12$&$11/6$&$7/12$&$1/2$\\
Z&$25/12$&$7/3$&$1/2$&$1/2$\\
\bottomrule
\end{tabular}
\end{center}

\emph{Map R.}
Put $u=2/T-1$. Then $u^2=1-y=x^2/C$ and $T=2/(1+u)$.
If $q\mid Y=C$, then $n=v(Y)\ge11$ and $v(T)=v(2)+n/2$.
A quadratic extension followed by a sixth root gives
$h_2\le3,h_3\le2$. Use $W=U$ in \eqref{e:wild} to obtain
$3-(1+11/2)/6=23/12$ at 2 and, using \eqref{eb:4},
$2-11/12-1/2=7/12$ at 3.

If both terms are odd, $x$ is even. The square root in
$u=x\sqrt{1/C}$ is a unit and its first coefficient has valuation
at least $-1$ by the quadratic relation. Thus $v_2(\partial u)\ge0$.
The equation $(1+u)U^6=2$ with $v_2(U)=1/6$ gives
$v_2(\partial U)\ge-11/6$. If both terms are units at 3, $u$
lies in an unramified field and $1+u$ is a unit since
$(1-u)(1+u)=y$. Thus $T$ is an unramified unit and does not
reduce to one. From $U^6=T$ we obtain $v_3(\partial U)\ge-1$
and apply \eqref{eb:4}.

\emph{Map Z.}
Put $u=2/D_1^2-1$. Then $u^2=1-y=-x^2/A$. A tower of at most two quadratic
extensions contains $D_1$, with $h_2\le3$ and $h_3=1$.
If $2\mid Y=A$, then $n=v_2(Y)\ge5$ and
$v_2(D_1)=(n+2)/4\ge7/4$, giving $v_2(\partial D_1)\ge-5/4$.
Now $2T=1+D_1$ is a unit. For $V=1/U$ we have $(1+D_1)V^6=2$
and $v_2(V)=1/6$. The polynomial rule gives
\begin{equation}\label{e:dyadic}
 v_2(\partial V)\ge
 \min(0,1+v_2(\partial D_1))-11/6\ge-25/12 .
\end{equation}
If both terms are odd then $x$ is even and $u=x\sqrt{-1/A}$
satisfies $v_2(\partial u)\ge0$. From $(1+u)D_1^2=2$ get
$v_2(D_1)=1/2$ and $v_2(\partial D_1)\ge-3/2$. Substitution
in the first inequality of \eqref{e:dyadic} gives $-7/3$.
This is where keeping the quadratic equation before extracting
the sixth root matters.

If $3\mid Y$, then $n=v_3(Y)\ge5$ and $v_3(D_1)=n/4$. Tameness
gives $v_3(\partial D_1)\ge n/4-1\ge0$. Both $T=(1+D_1)/2$
and $1-T$ are units and $v_3(\partial T)\ge0$. If $3\nmid X_1Y$,
then $u=x\sqrt{-1/A}$ is unramified and $1\pm u$ are units.
Thus $D_1$ is an unramified unit, and $D_1^2-1$ is a unit by
the formula for $y$. Again $T,1-T$ are units with integral
first coefficients. In both cases use $U^6=T$ and \eqref{eb:4}.

\subsection{The upper bound}
Write $J_R(b)=J(1.326,b,5)$ and $J_Z(b)=J(1.381,b,11)$.
When $q\mid X_1$, add to $J_R(b)$ or $J_Z(b)$ the costs
\eqref{e:zero} with the multiplicities above, subtracting
$3/2$ at 3 once for the three short rows. For instance the Z
entry at 3 is
\[
 J_Z(3/2)+6O_3(1/2)+12O_3(7/12)-3/2=87\,573/22\,000.
\]
Otherwise the cost is $dO_q(\ell_0)$. The total deficits before
multiplication by $\log q$ are bounded as follows.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Map & $q$ & $q\mid X_1$ & $q\mid Y$ & $q\nmid X_1Y$ & $B_q$\\\midrule
R&2&$4139/500$&$15/2$&7&$17/2$\\
R&3&$8167/3000$&$13/6$&$5/3$&3\\
Z&2&$37\,991/2200$&17&20&20\\
Z&3&$87\,573/22\,000$&$10/3$&$10/3$&4\\
\bottomrule
\end{tabular}
\end{center}
Sum \eqref{e:multi} with the paired estimates. Since
$S_1+\Phi<0.302317$ and $\log|X_1|\ge H-\log2$, we obtain
\begin{equation}\label{e:trianglebound}
 H<\frac{\log N+0.302317d+(B_2+r)\log2+B_3\log3}{r-1-\epsilon}.
\end{equation}
For R the denominator is $993/5500$ and the numerator is below
$15.526265$, giving $H<86$. For Z they are $3691/11\,000$ and
less than $30.547775$, giving $H<91.04$. The rational checks in
\texttt{verify.py} use the logarithmic series, Machin's identity
with alternating remainders for $\pi$, and the lower bound for
$\gamma$ in \cite[\S4.2]{OB}. Thus $H<132\log2$.

\subsection{Checking both orders of enumeration}
Enumerate the $93\,357\,955$ representations $P=a^j<2^{132}$ for
$a\ge2,j\ge5$ and the $10\,024$ representations $Q=c^k<2^{132}$
for $c\ge2,k\ge11$. Keep repeated values with different
exponents. The three signs give $2\,807\,460\,422\,760$ tests.
The negative sum cannot be a positive square.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Candidate & Pairs & Coprime after 20 moduli & Coprime after 16 & Solutions\\\midrule
$P+Q$&935\,820\,140\,920&517\,461&10\,248\,909&0\\
$P-Q$&935\,820\,140\,920&359\,970&7\,775\,870&0\\
$Q-P$&935\,820\,140\,920&533\,015&11\,233\,489&0\\
\bottomrule
\end{tabular}
\end{center}
The first implementation intersects bit sets of $Q$ for each
$P$ using the square images modulo
$64,27,25,7,11,13,17,19,23,29,31,37,41,43,47,53,59,61,67,71$.
The second starts from $Q$ and uses periodic words for $64$
successive bases $a$. Each program tests every surviving coprime
pair whose candidate exceeds one by an exact GMP square test or
integer square root with remainder. A direct Python integer scan
also checks $3\,155\,508$ signed pairs with both powers below $2^{58}$.
This proves Proposition~\ref{p:mix}.\hfill$\square$

\section{A square, a cube and a large prime exponent}\label{s:cubicupper}
Consider the same signed equation with $|A|=a^3$, $|C|=c^p$
for a prime $p\ge31$ and all three absolute bases greater than one.
Take $y=A/C$. If $|A|\ge|C|$ use P to measure $A$.
Otherwise use Q to measure $C$. In either case write $X_*$ for
the measured term, so $|X_*|\ge M/2$.

The reciprocal elimination used for R and Z now gives the following
polynomials up to nonzero constant factors.
\begin{align*}
 \mathrm P\quad &y(4y-125)(27y-125)^2(27y+512)^2,\\
 \mathrm Q\quad &(4y-125)^2(8y-1331)(64y+125)^2
                  (4096y^2+452\,800y-166\,375)^2 .
\end{align*}
The reduced denominator $c^p\ge2^{31}$ exceeds every leading
coefficient of the displayed factors in absolute value. Thus
every mark is nonrational. The sums of the absolute coefficients
of $f$ and $g_0$ are $N_{\mathrm P}=2064$ and $N_{\mathrm Q}=36\,153$. Thus we use $C_\infty=\log N+dS_1$. At good primes the maximum
indices above $A,x^2,C$ are $3,2,18$ for P and $3,2,24$ for Q.
There is no loss at unmeasured centers. For P use $m_0=3$
with $w_*=1.36/3,1.04/3$ and $r=1.20$. For Q the preceding
$m_0=11$ calculation allows $r=1.377$.

At 2 and 3 the field of $T$ has degree at most four for P.
For Q first solve a cubic in $J$ and then a quadratic for $T$.
Including the sixth root step gives $h_2\le4$ and $h_3\le3$.
If $m=v(X_*)>6$, solve at $T=1+\delta$ using $f/g_0$ on P
and $g_0/f$ on Q. The depths at 2 and 3 are $(m-3,m)$ for P
and $(m-2,m-3)$ for Q. Indeed the relevant numerators are
$-\delta(8-\delta)^3$ and $108(1+\delta)\delta$.
At the indicated depths the normalized reductions are linear
with unit leading coefficient. Lifting the sixth roots as before
gives contact at least $m-6$ at all six points. With weights
$(m-6)w_*$ one loses at most $6r$ relative to the chosen rate
and at most $h_q/2$ per point for the first coefficient by
\eqref{e:wild}. Use zero weight elsewhere, and everywhere if
$m\le6$. Thus the total loss is at most $6r+dh_q/2$ in either
case. Summation gives
\[
 H<\frac{\log N+0.302317d+(d/2)(4\log2+3\log3)
             +r(7\log2+6\log3)}{r-1}.
\]
The bounds are $H<508$ on P and $H<389$ on Q. We next prove
that every such solution requires $H>248\log10>508$.

% sieves.tex
\section{A trace sieve uniform in the prime exponent}\label{s:cubic}
Consider a primitive solution $u^2+v^3=z^p$ with $p\ge31$ prime
and $|u|,|v|,|z|>1$. We take $u>0$ and keep both signs of $v,z$.
The curve
\begin{equation}\label{eq:cubic}
 E_{u,v}\colon Y^2=X^3+3vX-2u,\qquad
 \Delta=-1728z^p,\qquad j=1728v^3/z^p
\end{equation}
gives information about $z$ without an upper bound on $u$ or $v$.

\subsection{Fixed comparison data}
By Freitas, Naskr\k{e}cki and Stoll
\cite[Lemma 2.3 and Proposition 2.4]{FNS}, a quadratic twist by
$d\in\{1,-1,2,-2,3,-3,6,-6\}$ has the same mod $p$ representation
as a curve $E_0$ in the following list. The five columns of a model
are $a_1,a_2,a_3,a_4,a_6$ in the usual Weierstrass equation.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$E_0$ & $a_1$ & $a_2$ & $a_3$ & $a_4$ & $a_6$ & $j(E_0)$\\
\midrule
$27\mathrm a1$  &0&0&1&0&$-7$&0\\
$54\mathrm a1$  &1&$-1$&0&12&8&$9261/8$\\
$96\mathrm a1$  &0&1&0&$-2$&0&$21\,952/9$\\
$288\mathrm a1$ &0&0&0&3&0&1728\\
$864\mathrm a1$ &0&0&0&$-3$&6&$-216$\\
$864\mathrm b1$ &0&0&0&$-24$&48&$-13\,824$\\
$864\mathrm c1$ &0&0&0&24&$-16$&1536\\
\bottomrule
\end{tabular}
\end{center}
The same ordered pair $(E_0,d)$ must work at every prime.
If $q\in\{2,3\}$ divides $z$, the pole order of $j$ is
$p v_q(z)-v_q(1728)>0$, prime to $p$. The Tate curve therefore
gives an inertia element of order $p$, which survives a quadratic
twist. Indeed, over the at most quadratic splitting extension,
the valuation of the Tate parameter remains prime to $p$, and
its $p$th root has ramification index divisible by $p$.
Potentially good reduction would give inertia of order dividing
$24$ on the prime-to-$q$ Tate module. The last column now forces
$54\mathrm a1$ when $2\mid z$ and $96\mathrm a1$ when $3\mid z$.

For $\ell\ge5$ prime, $\ell\ne p$, write
$t_\ell=(\frac d\ell)a_\ell(E_0)$. If $\ell\mid z$, the Frey
curve is multiplicative at $\ell$. The semisimple Frobenius
eigenvalues there are $1,\ell$ up to common sign modulo $p$, so
\begin{equation}\label{eq:bad}
 t_\ell\equiv\pm(\ell+1)\pmod p .
\end{equation}
Otherwise one needs some $x,y\in\F_\ell$ satisfying
\begin{equation}\label{eq:trace}
 x^2+y^3=z^p,\qquad
 -\sum_{w\in\F_\ell}\left(\frac{w^3+3yw-2x}{\ell}\right)
       \equiv t_\ell\pmod p .
\end{equation}
These local witnesses may change with $\ell$.

\begin{lemma}\label{l:orbit}
For primes $p>251$ and primes $5\le\ell\le211$, the necessary test
depends only on $z\bmod\ell$, $(E_0,d)$ and $p\bmod12$.
Moreover, for any $\ell$ with $4\sqrt\ell<251$ the same conclusion
holds at good primes $\ell\ne p$.
\end{lemma}
\begin{proof}
When $\ell\le211$, the inequalities
$0<\ell+1-2\sqrt\ell$ and $\ell+1+2\sqrt\ell<251$ exclude
\eqref{eq:bad} by Hasse's bound. At good primes that bound makes
the congruence in \eqref{eq:trace} an equality of integers
when $4\sqrt\ell<251$. Multiplication of $z^p$ by $w^{12}$
for $w\in\F_\ell^\times$ corresponds to the bijection
\[
 (x,y)\longmapsto (w^6x,w^4y).
\]
The corresponding curves are isomorphic by the change
$(X,Y)\mapsto(w^2X,w^3Y)$. Thus the set of traces is unchanged.
Take $p=r+12m$ with $r\in\{1,5,7,11\}$ and use $w=z^m$.
\end{proof}

\subsection{The finite calculation}
For $31\le p\le251$ the $44$ primes are tested separately, using
all primes $5\le\ell\le397$ except $p$. For $p>251$ use the four
classes of Lemma~\ref{l:orbit} and $\ell\le211$.
At each prime compute the set of traces for every nonzero right
side in \eqref{eq:trace} by running through $\F_\ell^2$.
For each possible residue of $z$ record the acceptable comparisons
in a word of $56$ bits. In the order of the displayed curves and
twists, bit $8i+j$ represents the pair of indices $i,j$, starting
at zero. For a fixed signed $z$, intersect the words over all primes,
starting with the restrictions at two and three. A zero word
rules out $z$.

\begin{table}[!ht]
\centering\small
\caption{Nonzero words for $2\le |z|\le10^8$. An entry is counted
once per prime or exponent class, irrespective of the number of bits.}
\label{tab:cub}
\begin{tabular}{@{}lrrr@{}}\toprule
Exponent & Total & Supported on $\{2,3\}$ & Other bases\\\midrule
$31\le p\le251$ &622&616&6\\
$p>251,\ p\equiv1\pmod{12}$ &18&14&4\\
$p>251,\ p\equiv5\pmod{12}$ &18&14&4\\
$p>251,\ p\equiv7\pmod{12}$ &16&14&2\\
$p>251,\ p\equiv11\pmod{12}$ &18&14&4\\\midrule
Total &692&672&20\\\bottomrule
\end{tabular}
\end{table}

For the last column a single additional good prime per word
suffices. Each row below gives the number of words eliminated
using the indicated prime, tested directly against the original word.
\[
\begin{array}{c|rrrrrrrrrr}
 \ell&223&229&241&257&271&373&409&433&1087&2251\\ \hline
 \text{words}&5&3&2&1&2&1&1&2&2&1
\end{array}
\]
For the unbounded classes the additional primes are at most $373$.
We discard any $\ell>251$ congruent to the exponent class modulo
$12$, so that $\ell$ cannot equal $p$. For example, in class
$7$ the word for $z=13\,400\,033$ is eliminated at $373$.
A test at $367$ alone would miss the possibility $p=367$.
All these supplementary tests use $\ell\nmid z$.

\subsection{Bases supported on two and three}
If $|z|$ is supported on $\{2,3\}$, \eqref{eq:cubic} has good
reduction outside that set. For each pair $(c_4,c_6)$ in the
corresponding complete list of von K\"anel and Matschke \cite{vKM}
compute
\[
 (U,V)=\frac{(c_4^3,c_6^2)}{\gcd(c_4^3,c_6^2)},\qquad Z=|U-V| .
\]
These ratios are invariant under changes of model. For our curve
$c_4=-144v$ and $c_6=1728u$, so primitivity gives
$(U,V)=(-v^3,u^2)$ and $Z=|z|^p$.
Of the $752$ models, the conditions that $|U|,V,Z$ exceed one,
$|U|$ be a cube, $V$ a square and $Z$ supported on $\{2,3\}$
leave $23$ distinct ratios. Only two have
$\gcd(v_2(Z),v_3(Z))\ge7$. Their $(V,U,Z)$ are
\[
 (169,-343,512),\qquad (5041,4913,128).
\]
The largest exponent is nine. This excludes all $672$ words
supported on $\{2,3\}$ in Table~\ref{tab:cub}. The argument
works independently of the bound on $z$.

Thus $|z|>10^8$ and $H\ge p\log|z|>248\log10>508$, contradicting Section~\ref{s:cubicupper}.

% close.tex
\section{Completion of the classification}\label{s:end}
\begin{proof}[Proof of Theorem~\ref{t:fc}]
Suppose a triple outside Table~\ref{tab:ten} exists.
By Lemma~\ref{l:reduction} it has a representation of type
$\mathrm I$ or $\mathrm{II}$ with all bases greater than one.
In type $\mathrm I$ put the square on the left, absorbing signs
in the two odd powers. The bound of Section~\ref{s:cubicupper}
and the lower bound of Section~\ref{s:cubic} contradict one
another. In type $\mathrm{II}$ multiply the relation by a sign
so that the coefficient of the square is positive. Move the
term with exponent $k$ to the right and allow the two remaining
powers their resulting signs. This is exactly \eqref{e:mixed},
excluded by Proposition~\ref{p:mix}. Each row in the table is
primitive and satisfies \eqref{e:hyp} by direct calculation.
The values remain unchanged under the divisor reductions.
\end{proof}

\begin{corollary}\label{t:gap}
Fix $d\ge2$ and $k\ge6$. Exactly $2^{\omega(d)-1}$ coprime pairs
of positive squares have difference $d^k$, where $\omega(d)$
counts distinct prime divisors. As $d,k$ vary in this range, the only
coprime pairs of positive perfect powers with difference $d^k$ and
at least one nonsquare are
\begin{align*}
 71^2-17^3&=2^7, &21\,063\,928^2-76\,271^3&=17^7,\\
 30\,042\,907^2-96\,222^3&=43^8, &15\,613^3-1\,549\,034^2&=33^8 .
\end{align*}
\end{corollary}
\begin{proof}

Write $A>B$ for the endpoints. Suppose first that \(A=X^2,\ B=Y^2\), where \(X>Y>0,\ (X,Y)=1\). If \(d\) is odd, \(X,Y\) have opposite parity, so \(X-Y,X+Y\) are coprime odd numbers. The bijection with positive factor pairs is
\begin{equation}\label{e:odd}
 rs=d^k,\quad (r,s)=1,\quad r<s,\qquad
                 (X,Y)=\left(\frac{s+r}{2},\frac{s-r}{2}\right).
\end{equation}
For even \(d\), both \(X,Y\) are odd and \((X-Y)/2,(X+Y)/2\) are coprime and of opposite parity. Thus
\begin{equation}\label{e:even}
 rs=d^k/4,\quad(r,s)=1,\quad r<s,\qquad (X,Y)=(s+r,s-r).
\end{equation}
The product \(d^k/4\) retains the prime \(2\) and is even for every \(k\ge6\). Conversely in \eqref{e:odd} any common divisor of \(X,Y\) divides \(r,s\). In \eqref{e:even} a common divisor is odd and divides \(2r,2s\). Thus every choice is primitive. Assigning each full prime power wholly to either factor, and dividing by interchange, gives exactly \(2^{\omega(d)-1}\) choices. Each determines both endpoint values uniquely.

Now suppose at least one endpoint is a nonsquare. If $B=1$,
Mih\u{a}ilescu's theorem would give $d^k=8$, impossible for $k\ge6$.
Otherwise choose exponents $r,s\ge2$ for $A,B$. At least one is
at least three. Since $\gcd(A,B)=1$, both endpoints are coprime
to $d$. We have
\[
  \frac1r+\frac1s+\frac1k\le\frac12+\frac13+\frac16=1.
\]
In the equality case the relation is $u^2=v^3\pm d^6$. Thus
$(v/d^2,u/d^3)$ lies on $Y^2=X^3\pm1$. Every affine rational point
on these two curves has integral first coordinate
\cite{BCDY,Mordell}, whereas $d>1$ and $\gcd(v,d)=1$.

In the strict case apply Theorem~\ref{t:fc} to $B+d^k=A$.
The gap must be a summand. For each nonunit summand $m$ in
Table~\ref{tab:ten}, take all divisors $k\ge6$ of
$\gcd_{p\mid m}v_p(m)$. The only possibilities for $d^k$ are
$2^7,17^7,43^8,33^8$, each with the displayed exponent alone.
In each case a remaining endpoint is a nonsquare, giving the
four pairs claimed.
\end{proof}

\section*{Computational supplement}
The separate archive \texttt{Hotta\_Perfect\_Powers\_RG\_Revised.zip}
contains the programs, expected outputs,
a replay script and \mbox{SHA-256} checksums. The Beal computations
check the rational bounds and enumerate a quadratic factor and the remaining base ranges.
The Pillai computations check the constants, the quadratic and
cubic descents, and the complete tables. The Fermat--Catalan
computations check the maps, numerical inequalities, both orders
of the search, and the trace and support sieves. The file \texttt{consistency.py} also checks the printed identities, the seven curve models and the signs in the parametrization for $(2,9,4)$. The additional check \texttt{audit.py} enumerates perfect powers up
to $2^{40}$ independently, compares every appendix row, and extracts
the four gaps from Table~\ref{tab:ten}. Run the checks offline with
\mbox{\texttt{bash checks/run.sh}}. They verify the indicated finite steps.
The analytic comparisons and cited classifications require their
respective mathematical proofs.

\Needspace{12\baselineskip}
\section*{Declaration on the use of artificial intelligence}
The author wrote the manuscript and directed every stage of the proof,
including the choice of methods, the design of the finite searches,
and the review of the arguments and computations.
Under the author's direction, OpenAI ChatGPT and OpenAI Codex
(\mbox{GPT-6}) drafted most of the English text. The author revised
those drafts and used the same tools to develop and check arguments,
compare sources, prepare the \LaTeX{} files, and write and run the
verification programs. The author checked and understood all parts
of this work, including each proof and the reasoning behind each
computational exclusion. The arguments have not undergone independent
peer review or formal verification. The author takes full responsibility
for the mathematical arguments, the computational results, and the final text.

% refs.tex
\begingroup
\renewcommand{\bibliofont}{\small}

\endgroup

% values.tex
\appendix
\clearpage
\section{Pillai pairs for gaps from one through 101}\label{s:values}
For $1\le k\le101$, read an entry \(B\) as the pair \((B,B+k)\). A superscript \(\ast\) marks consecutive powers. The columns \(V,R\) count value pairs and ordered exponent representations. An empty row has $V=R=0$.
\par\smallskip\noindent\textsc{Gaps 1--34}\par
\begin{center}\small
\begin{tabular}{@{}r@{\quad}rr@{\quad}>{\raggedright\arraybackslash}p{0.744\linewidth}@{}}\toprule
\(k\)&\(V\)&\(R\)&Lower endpoints \(B\)\\\midrule
1&1&1&\(8^{\ast}\)\\[1.2pt]
2&1&1&\(25^{\ast}\)\\[1.2pt]
3&1&1&\(125^{\ast}\)\\[1.2pt]
4&3&3&\(4^{\ast}\),\hspace{.36em plus .08em minus .05em}\(32^{\ast}\),\hspace{.36em plus .08em minus .05em}\(121^{\ast}\)\\[1.2pt]
5&2&2&\(4\),\hspace{.36em plus .08em minus .05em}\(27^{\ast}\)\\[1.2pt]
6&0&0&\(\varnothing\)\\[1.2pt]
7&4&7&\(9^{\ast}\),\hspace{.36em plus .08em minus .05em}\(25\),\hspace{.36em plus .08em minus .05em}\(121\),\hspace{.36em plus .08em minus .05em}\(32\,761^{\ast}\)\\[1.2pt]
8&2&3&\(8\),\hspace{.36em plus .08em minus .05em}\(97\,336^{\ast}\)\\[1.2pt]
9&4&5&\(16^{\ast}\),\hspace{.36em plus .08em minus .05em}\(27\),\hspace{.36em plus .08em minus .05em}\(216^{\ast}\),\hspace{.36em plus .08em minus .05em}\(64\,000^{\ast}\)\\[1.2pt]
10&1&1&\(2187^{\ast}\)\\[1.2pt]
11&4&5&\(16\),\hspace{.36em plus .08em minus .05em}\(25\),\hspace{.36em plus .08em minus .05em}\(3125^{\ast}\),\hspace{.36em plus .08em minus .05em}\(3364^{\ast}\)\\[1.2pt]
12&2&3&\(4\),\hspace{.36em plus .08em minus .05em}\(2197^{\ast}\)\\[1.2pt]
13&3&5&\(36^{\ast}\),\hspace{.36em plus .08em minus .05em}\(243^{\ast}\),\hspace{.36em plus .08em minus .05em}\(4900^{\ast}\)\\[1.2pt]
14&0&0&\(\varnothing\)\\[1.2pt]
15&2&4&\(49^{\ast}\),\hspace{.36em plus .08em minus .05em}\(1\,295\,029^{\ast}\)\\[1.2pt]
16&3&4&\(9\),\hspace{.36em plus .08em minus .05em}\(16\),\hspace{.36em plus .08em minus .05em}\(128^{\ast}\)\\[1.2pt]
17&7&13&\(8\),\hspace{.36em plus .08em minus .05em}\(32\),\hspace{.36em plus .08em minus .05em}\(64^{\ast}\),\hspace{.36em plus .08em minus .05em}\(512^{\ast}\),\hspace{.36em plus .08em minus .05em}\(79\,507^{\ast}\),\hspace{.36em plus .08em minus .05em}\(140\,608^{\ast}\),\hspace{.36em plus .08em minus .05em}\(143\,384\,152\,904^{\ast}\)\\[1.2pt]
18&3&3&\(9\),\hspace{.36em plus .08em minus .05em}\(225^{\ast}\),\hspace{.36em plus .08em minus .05em}\(343^{\ast}\)\\[1.2pt]
19&5&6&\(8\),\hspace{.36em plus .08em minus .05em}\(81^{\ast}\),\hspace{.36em plus .08em minus .05em}\(125\),\hspace{.36em plus .08em minus .05em}\(324^{\ast}\),\hspace{.36em plus .08em minus .05em}\(503\,284\,356^{\ast}\)\\[1.2pt]
20&2&3&\(16\),\hspace{.36em plus .08em minus .05em}\(196^{\ast}\)\\[1.2pt]
21&2&2&\(4\),\hspace{.36em plus .08em minus .05em}\(100^{\ast}\)\\[1.2pt]
22&2&2&\(27\),\hspace{.36em plus .08em minus .05em}\(2187\)\\[1.2pt]
23&4&4&\(4\),\hspace{.36em plus .08em minus .05em}\(9\),\hspace{.36em plus .08em minus .05em}\(121\),\hspace{.36em plus .08em minus .05em}\(2025^{\ast}\)\\[1.2pt]
24&4&6&\(8\),\hspace{.36em plus .08em minus .05em}\(25\),\hspace{.36em plus .08em minus .05em}\(1000^{\ast}\),\hspace{.36em plus .08em minus .05em}\(542\,939\,080\,312^{\ast}\)\\[1.2pt]
25&2&2&\(100\),\hspace{.36em plus .08em minus .05em}\(144^{\ast}\)\\[1.2pt]
26&2&2&\(42\,849^{\ast}\),\hspace{.36em plus .08em minus .05em}\(6\,436\,343^{\ast}\)\\[1.2pt]
27&3&3&\(9\),\hspace{.36em plus .08em minus .05em}\(169^{\ast}\),\hspace{.36em plus .08em minus .05em}\(216\)\\[1.2pt]
28&7&11&\(4\),\hspace{.36em plus .08em minus .05em}\(8\),\hspace{.36em plus .08em minus .05em}\(36\),\hspace{.36em plus .08em minus .05em}\(100\),\hspace{.36em plus .08em minus .05em}\(484^{\ast}\),\hspace{.36em plus .08em minus .05em}\(50\,625^{\ast}\),\hspace{.36em plus .08em minus .05em}\(131\,044^{\ast}\)\\[1.2pt]
29&1&1&\(196\)\\[1.2pt]
30&1&1&\(6859^{\ast}\)\\[1.2pt]
31&1&3&\(225\)\\[1.2pt]
32&4&7&\(4\),\hspace{.36em plus .08em minus .05em}\(32\),\hspace{.36em plus .08em minus .05em}\(49\),\hspace{.36em plus .08em minus .05em}\(7744^{\ast}\)\\[1.2pt]
33&2&5&\(16\),\hspace{.36em plus .08em minus .05em}\(256^{\ast}\)\\[1.2pt]
34&0&0&\(\varnothing\)\\[1.2pt]
\midrule \multicolumn{1}{@{}r}{Total}&85&119&\\ \bottomrule\end{tabular}\end{center}
\smallskip\noindent For example, the row at \(k=7\) encodes four pairs. The pair \(32\,761,32\,768\) contributes three representations, since \(32\,768=32^3=8^5=2^{15}\) and \(32\,761=181^2\).
\clearpage
\par\smallskip\noindent\textsc{Gaps 35--68}\par
\begin{center}\small
\begin{tabular}{@{}r@{\quad}rr@{\quad}>{\raggedright\arraybackslash}p{0.744\linewidth}@{}}\toprule
\(k\)&\(V\)&\(R\)&Lower endpoints \(B\)\\\midrule
35&2&3&\(289^{\ast}\),\hspace{.36em plus .08em minus .05em}\(1296^{\ast}\)\\[1.2pt]
36&2&4&\(64\),\hspace{.36em plus .08em minus .05em}\(1728^{\ast}\)\\[1.2pt]
37&3&7&\(27\),\hspace{.36em plus .08em minus .05em}\(324\),\hspace{.36em plus .08em minus .05em}\(14\,348\,907^{\ast}\)\\[1.2pt]
38&1&1&\(1331^{\ast}\)\\[1.2pt]
39&4&6&\(25\),\hspace{.36em plus .08em minus .05em}\(361^{\ast}\),\hspace{.36em plus .08em minus .05em}\(961^{\ast}\),\hspace{.36em plus .08em minus .05em}\(10\,609^{\ast}\)\\[1.2pt]
40&4&7&\(9\),\hspace{.36em plus .08em minus .05em}\(81\),\hspace{.36em plus .08em minus .05em}\(216\),\hspace{.36em plus .08em minus .05em}\(2704^{\ast}\)\\[1.2pt]
41&3&3&\(8\),\hspace{.36em plus .08em minus .05em}\(128\),\hspace{.36em plus .08em minus .05em}\(400^{\ast}\)\\[1.2pt]
42&0&0&\(\varnothing\)\\[1.2pt]
43&1&1&\(441^{\ast}\)\\[1.2pt]
44&3&4&\(81\),\hspace{.36em plus .08em minus .05em}\(100\),\hspace{.36em plus .08em minus .05em}\(125\)\\[1.2pt]
45&4&5&\(4\),\hspace{.36em plus .08em minus .05em}\(36\),\hspace{.36em plus .08em minus .05em}\(484\),\hspace{.36em plus .08em minus .05em}\(9216^{\ast}\)\\[1.2pt]
46&1&1&\(243\)\\[1.2pt]
47&6&7&\(81\),\hspace{.36em plus .08em minus .05em}\(169\),\hspace{.36em plus .08em minus .05em}\(196\),\hspace{.36em plus .08em minus .05em}\(529^{\ast}\),\hspace{.36em plus .08em minus .05em}\(1681^{\ast}\),\hspace{.36em plus .08em minus .05em}\(250\,000^{\ast}\)\\[1.2pt]
48&3&8&\(16\),\hspace{.36em plus .08em minus .05em}\(121\),\hspace{.36em plus .08em minus .05em}\(21\,904^{\ast}\)\\[1.2pt]
49&3&5&\(32\),\hspace{.36em plus .08em minus .05em}\(576^{\ast}\),\hspace{.36em plus .08em minus .05em}\(274\,576^{\ast}\)\\[1.2pt]
50&0&0&\(\varnothing\)\\[1.2pt]
51&2&3&\(49\),\hspace{.36em plus .08em minus .05em}\(625^{\ast}\)\\[1.2pt]
52&1&1&\(144\)\\[1.2pt]
53&2&4&\(676^{\ast}\),\hspace{.36em plus .08em minus .05em}\(24\,336^{\ast}\)\\[1.2pt]
54&2&3&\(27\),\hspace{.36em plus .08em minus .05em}\(289\)\\[1.2pt]
55&3&7&\(9\),\hspace{.36em plus .08em minus .05em}\(729^{\ast}\),\hspace{.36em plus .08em minus .05em}\(175\,561^{\ast}\)\\[1.2pt]
56&4&7&\(8\),\hspace{.36em plus .08em minus .05em}\(25\),\hspace{.36em plus .08em minus .05em}\(169\),\hspace{.36em plus .08em minus .05em}\(5776^{\ast}\)\\[1.2pt]
57&3&5&\(64\),\hspace{.36em plus .08em minus .05em}\(343\),\hspace{.36em plus .08em minus .05em}\(784^{\ast}\)\\[1.2pt]
58&0&0&\(\varnothing\)\\[1.2pt]
59&1&1&\(841^{\ast}\)\\[1.2pt]
60&4&8&\(4\),\hspace{.36em plus .08em minus .05em}\(196\),\hspace{.36em plus .08em minus .05em}\(2\,515\,396^{\ast}\),\hspace{.36em plus .08em minus .05em}\(2\,535\,525\,316^{\ast}\)\\[1.2pt]
61&2&4&\(64\),\hspace{.36em plus .08em minus .05em}\(900^{\ast}\)\\[1.2pt]
62&0&0&\(\varnothing\)\\[1.2pt]
63&3&6&\(81\),\hspace{.36em plus .08em minus .05em}\(961\),\hspace{.36em plus .08em minus .05em}\(183\,250\,369^{\ast}\)\\[1.2pt]
64&4&7&\(36\),\hspace{.36em plus .08em minus .05em}\(64\),\hspace{.36em plus .08em minus .05em}\(225\),\hspace{.36em plus .08em minus .05em}\(512\)\\[1.2pt]
65&4&9&\(16\),\hspace{.36em plus .08em minus .05em}\(1024^{\ast}\),\hspace{.36em plus .08em minus .05em}\(2744^{\ast}\),\hspace{.36em plus .08em minus .05em}\(199\,176\,704^{\ast}\)\\[1.2pt]
66&0&0&\(\varnothing\)\\[1.2pt]
67&2&2&\(1089^{\ast}\),\hspace{.36em plus .08em minus .05em}\(12\,100^{\ast}\)\\[1.2pt]
68&5&7&\(32\),\hspace{.36em plus .08em minus .05em}\(128\),\hspace{.36em plus .08em minus .05em}\(256\),\hspace{.36em plus .08em minus .05em}\(2048^{\ast}\),\hspace{.36em plus .08em minus .05em}\(3\,511\,808^{\ast}\)\\[1.2pt]
\midrule \multicolumn{1}{@{}r}{Total}&82&136&\\ \bottomrule\end{tabular}\end{center}
\clearpage
\par\smallskip\noindent\textsc{Gaps 69--101}\par
\begin{center}\small
\begin{tabular}{@{}r@{\quad}rr@{\quad}>{\raggedright\arraybackslash}p{0.744\linewidth}@{}}\toprule
\(k\)&\(V\)&\(R\)&Lower endpoints \(B\)\\\midrule
69&2&2&\(100\),\hspace{.36em plus .08em minus .05em}\(1156^{\ast}\)\\[1.2pt]
70&0&0&\(\varnothing\)\\[1.2pt]
71&4&6&\(125\),\hspace{.36em plus .08em minus .05em}\(441\),\hspace{.36em plus .08em minus .05em}\(1225^{\ast}\),\hspace{.36em plus .08em minus .05em}\(2116^{\ast}\)\\[1.2pt]
72&4&5&\(9\),\hspace{.36em plus .08em minus .05em}\(49\),\hspace{.36em plus .08em minus .05em}\(144\),\hspace{.36em plus .08em minus .05em}\(289\)\\[1.2pt]
73&6&8&\(8\),\hspace{.36em plus .08em minus .05em}\(27\),\hspace{.36em plus .08em minus .05em}\(216\),\hspace{.36em plus .08em minus .05em}\(1296\),\hspace{.36em plus .08em minus .05em}\(373\,248^{\ast}\),\hspace{.36em plus .08em minus .05em}\(45\,118\,016^{\ast}\)\\[1.2pt]
74&2&2&\(169\),\hspace{.36em plus .08em minus .05em}\(970\,225^{\ast}\)\\[1.2pt]
75&3&3&\(25\),\hspace{.36em plus .08em minus .05em}\(121\),\hspace{.36em plus .08em minus .05em}\(1369^{\ast}\)\\[1.2pt]
76&3&3&\(49\),\hspace{.36em plus .08em minus .05em}\(324\),\hspace{.36em plus .08em minus .05em}\(1\,030\,225^{\ast}\)\\[1.2pt]
77&2&3&\(4\),\hspace{.36em plus .08em minus .05em}\(1444^{\ast}\)\\[1.2pt]
78&0&0&\(\varnothing\)\\[1.2pt]
79&4&4&\(49\),\hspace{.36em plus .08em minus .05em}\(1521^{\ast}\),\hspace{.36em plus .08em minus .05em}\(7921^{\ast}\),\hspace{.36em plus .08em minus .05em}\(91\,125^{\ast}\)\\[1.2pt]
80&3&5&\(64\),\hspace{.36em plus .08em minus .05em}\(361\),\hspace{.36em plus .08em minus .05em}\(85\,184^{\ast}\)\\[1.2pt]
81&4&4&\(144\),\hspace{.36em plus .08em minus .05em}\(243\),\hspace{.36em plus .08em minus .05em}\(1600^{\ast}\),\hspace{.36em plus .08em minus .05em}\(2116\)\\[1.2pt]
82&0&0&\(\varnothing\)\\[1.2pt]
83&2&3&\(1681\),\hspace{.36em plus .08em minus .05em}\(19\,600^{\ast}\)\\[1.2pt]
84&2&3&\(16\),\hspace{.36em plus .08em minus .05em}\(400\)\\[1.2pt]
85&2&2&\(36\),\hspace{.36em plus .08em minus .05em}\(1764^{\ast}\)\\[1.2pt]
86&0&0&\(\varnothing\)\\[1.2pt]
87&3&7&\(169\),\hspace{.36em plus .08em minus .05em}\(256\),\hspace{.36em plus .08em minus .05em}\(1849^{\ast}\)\\[1.2pt]
88&3&4&\(81\),\hspace{.36em plus .08em minus .05em}\(128\),\hspace{.36em plus .08em minus .05em}\(441\)\\[1.2pt]
89&6&6&\(32\),\hspace{.36em plus .08em minus .05em}\(36\),\hspace{.36em plus .08em minus .05em}\(1000\),\hspace{.36em plus .08em minus .05em}\(1936^{\ast}\),\hspace{.36em plus .08em minus .05em}\(8192^{\ast}\),\hspace{.36em plus .08em minus .05em}\(166\,375^{\ast}\)\\[1.2pt]
90&0&0&\(\varnothing\)\\[1.2pt]
91&3&3&\(9\),\hspace{.36em plus .08em minus .05em}\(125\),\hspace{.36em plus .08em minus .05em}\(2025\)\\[1.2pt]
92&4&4&\(8\),\hspace{.36em plus .08em minus .05em}\(36\),\hspace{.36em plus .08em minus .05em}\(484\),\hspace{.36em plus .08em minus .05em}\(8100^{\ast}\)\\[1.2pt]
93&4&4&\(32\),\hspace{.36em plus .08em minus .05em}\(196\),\hspace{.36em plus .08em minus .05em}\(2116\),\hspace{.36em plus .08em minus .05em}\(16\,807^{\ast}\)\\[1.2pt]
94&2&2&\(27\),\hspace{.36em plus .08em minus .05em}\(177\,147^{\ast}\)\\[1.2pt]
95&4&5&\(49\),\hspace{.36em plus .08em minus .05em}\(121\),\hspace{.36em plus .08em minus .05em}\(2209^{\ast}\),\hspace{.36em plus .08em minus .05em}\(279\,841^{\ast}\)\\[1.2pt]
96&5&6&\(4\),\hspace{.36em plus .08em minus .05em}\(25\),\hspace{.36em plus .08em minus .05em}\(32\),\hspace{.36em plus .08em minus .05em}\(100\),\hspace{.36em plus .08em minus .05em}\(529\)\\[1.2pt]
97&3&4&\(128\),\hspace{.36em plus .08em minus .05em}\(2304^{\ast}\),\hspace{.36em plus .08em minus .05em}\(5832^{\ast}\)\\[1.2pt]
98&2&2&\(27\),\hspace{.36em plus .08em minus .05em}\(343\)\\[1.2pt]
99&3&4&\(144\),\hspace{.36em plus .08em minus .05em}\(225\),\hspace{.36em plus .08em minus .05em}\(2401^{\ast}\)\\[1.2pt]
100&10&10&\(25\),\hspace{.36em plus .08em minus .05em}\(125\),\hspace{.36em plus .08em minus .05em}\(243\),\hspace{.36em plus .08em minus .05em}\(576\),\hspace{.36em plus .08em minus .05em}\(900\),\hspace{.36em plus .08em minus .05em}\(3025^{\ast}\),\hspace{.36em plus .08em minus .05em}\(8000^{\ast}\),\hspace{.36em plus .08em minus .05em}\(13\,824^{\ast}\),\hspace{.36em plus .08em minus .05em}\(39\,204^{\ast}\),\hspace{.36em plus .08em minus .05em}\(18\,821\,096\,000^{\ast}\)\\[1.2pt]
101&3&3&\(27\),\hspace{.36em plus .08em minus .05em}\(2500^{\ast}\),\hspace{.36em plus .08em minus .05em}\(857\,375^{\ast}\)\\[1.2pt]
\midrule \multicolumn{1}{@{}r}{Total}&98&117&\\ \bottomrule\end{tabular}\end{center}
\noindent The three subtotals sum to \(V=265,\ R=372\). The following pages give every representation of the \(171\) distinct endpoints, including the \(15\) with more than one representation.
\clearpage
\subsection{All exponent representations of the endpoints}
For a pair \((B,B+k)\) in the preceding table, choose any representation of \(B+k\) and any representation of \(B\) from the list below. Their Cartesian product gives precisely the ordered representations counted by the column \(R\).
\begin{center}\small\begin{tabular}{@{}r@{\quad}l@{\qquad}r@{\quad}l@{}}\toprule Value&Representations&Value&Representations\\\midrule
\(4\)&\(2^{2}\)&\(1225\)&\(35^{2}\)\\
\(8\)&\(2^{3}\)&\(1296\)&\(36^{2}=6^{4}\)\\
\(9\)&\(3^{2}\)&\(1331\)&\(11^{3}\)\\
\(16\)&\(4^{2}=2^{4}\)&\(1369\)&\(37^{2}\)\\
\(25\)&\(5^{2}\)&\(1444\)&\(38^{2}\)\\
\(27\)&\(3^{3}\)&\(1521\)&\(39^{2}\)\\
\(32\)&\(2^{5}\)&\(1600\)&\(40^{2}\)\\
\(36\)&\(6^{2}\)&\(1681\)&\(41^{2}\)\\
\(49\)&\(7^{2}\)&\(1728\)&\(12^{3}\)\\
\(64\)&\(8^{2}=4^{3}=2^{6}\)&\(1764\)&\(42^{2}\)\\
\(81\)&\(9^{2}=3^{4}\)&\(1849\)&\(43^{2}\)\\
\(100\)&\(10^{2}\)&\(1936\)&\(44^{2}\)\\
\(121\)&\(11^{2}\)&\(2025\)&\(45^{2}\)\\
\(125\)&\(5^{3}\)&\(2048\)&\(2^{11}\)\\
\(128\)&\(2^{7}\)&\(2116\)&\(46^{2}\)\\
\(144\)&\(12^{2}\)&\(2187\)&\(3^{7}\)\\
\(169\)&\(13^{2}\)&\(2197\)&\(13^{3}\)\\
\(196\)&\(14^{2}\)&\(2209\)&\(47^{2}\)\\
\(216\)&\(6^{3}\)&\(2304\)&\(48^{2}\)\\
\(225\)&\(15^{2}\)&\(2401\)&\(49^{2}=7^{4}\)\\
\(243\)&\(3^{5}\)&\(2500\)&\(50^{2}\)\\
\(256\)&\(16^{2}=4^{4}=2^{8}\)&\(2601\)&\(51^{2}\)\\
\(289\)&\(17^{2}\)&\(2704\)&\(52^{2}\)\\
\(324\)&\(18^{2}\)&\(2744\)&\(14^{3}\)\\
\(343\)&\(7^{3}\)&\(2809\)&\(53^{2}\)\\
\(361\)&\(19^{2}\)&\(3025\)&\(55^{2}\)\\
\(400\)&\(20^{2}\)&\(3125\)&\(5^{5}\)\\
\(441\)&\(21^{2}\)&\(3136\)&\(56^{2}\)\\
\(484\)&\(22^{2}\)&\(3364\)&\(58^{2}\)\\
\(512\)&\(8^{3}=2^{9}\)&\(3375\)&\(15^{3}\)\\
\(529\)&\(23^{2}\)&\(4900\)&\(70^{2}\)\\
\(576\)&\(24^{2}\)&\(4913\)&\(17^{3}\)\\
\(625\)&\(25^{2}=5^{4}\)&\(5776\)&\(76^{2}\)\\
\(676\)&\(26^{2}\)&\(5832\)&\(18^{3}\)\\
\(729\)&\(27^{2}=9^{3}=3^{6}\)&\(5929\)&\(77^{2}\)\\
\(784\)&\(28^{2}\)&\(6859\)&\(19^{3}\)\\
\(841\)&\(29^{2}\)&\(6889\)&\(83^{2}\)\\
\(900\)&\(30^{2}\)&\(7744\)&\(88^{2}\)\\
\(961\)&\(31^{2}\)&\(7776\)&\(6^{5}\)\\
\(1000\)&\(10^{3}\)&\(7921\)&\(89^{2}\)\\
\(1024\)&\(32^{2}=4^{5}=2^{10}\)&\(8000\)&\(20^{3}\)\\
\(1089\)&\(33^{2}\)&\(8100\)&\(90^{2}\)\\
\(1156\)&\(34^{2}\)&\(8192\)&\(2^{13}\)\\
\bottomrule\end{tabular}\end{center}
\clearpage
\noindent\textsc{Exponent representations of the endpoints (continued)}\par\smallskip
\begin{center}\small\begin{tabular}{@{}r@{\quad}l@{\qquad}r@{\quad}l@{}}\toprule Value&Representations&Value&Representations\\\midrule
\(8281\)&\(91^{2}\)&\(177\,147\)&\(3^{11}\)\\
\(9216\)&\(96^{2}\)&\(177\,241\)&\(421^{2}\)\\
\(9261\)&\(21^{3}\)&\(250\,000\)&\(500^{2}\)\\
\(10\,609\)&\(103^{2}\)&\(250\,047\)&\(63^{3}\)\\
\(10\,648\)&\(22^{3}\)&\(274\,576\)&\(524^{2}\)\\
\(12\,100\)&\(110^{2}\)&\(274\,625\)&\(65^{3}\)\\
\(12\,167\)&\(23^{3}\)&\(279\,841\)&\(529^{2}=23^{4}\)\\
\(13\,824\)&\(24^{3}\)&\(279\,936\)&\(6^{7}\)\\
\(13\,924\)&\(118^{2}\)&\(373\,248\)&\(72^{3}\)\\
\(16\,807\)&\(7^{5}\)&\(373\,321\)&\(611^{2}\)\\
\(16\,900\)&\(130^{2}\)&\(857\,375\)&\(95^{3}\)\\
\(19\,600\)&\(140^{2}\)&\(857\,476\)&\(926^{2}\)\\
\(19\,683\)&\(27^{3}=3^{9}\)&\(970\,225\)&\(985^{2}\)\\
\(21\,904\)&\(148^{2}\)&\(970\,299\)&\(99^{3}\)\\
\(21\,952\)&\(28^{3}\)&\(1\,030\,225\)&\(1015^{2}\)\\
\(24\,336\)&\(156^{2}\)&\(1\,030\,301\)&\(101^{3}\)\\
\(24\,389\)&\(29^{3}\)&\(1\,295\,029\)&\(109^{3}\)\\
\(32\,761\)&\(181^{2}\)&\(1\,295\,044\)&\(1138^{2}\)\\
\(32\,768\)&\(32^{3}=8^{5}=2^{15}\)&\(2\,515\,396\)&\(1586^{2}\)\\
\(39\,204\)&\(198^{2}\)&\(2\,515\,456\)&\(136^{3}\)\\
\(39\,304\)&\(34^{3}\)&\(3\,511\,808\)&\(152^{3}\)\\
\(42\,849\)&\(207^{2}\)&\(3\,511\,876\)&\(1874^{2}\)\\
\(42\,875\)&\(35^{3}\)&\(6\,436\,343\)&\(23^{5}\)\\
\(50\,625\)&\(225^{2}=15^{4}\)&\(6\,436\,369\)&\(2537^{2}\)\\
\(50\,653\)&\(37^{3}\)&\(14\,348\,907\)&\(243^{3}=27^{5}=3^{15}\)\\
\(64\,000\)&\(40^{3}\)&\(14\,348\,944\)&\(3788^{2}\)\\
\(64\,009\)&\(253^{2}\)&\(45\,118\,016\)&\(356^{3}\)\\
\(79\,507\)&\(43^{3}\)&\(45\,118\,089\)&\(6717^{2}\)\\
\(79\,524\)&\(282^{2}\)&\(183\,250\,369\)&\(13\,537^{2}\)\\
\(85\,184\)&\(44^{3}\)&\(183\,250\,432\)&\(568^{3}\)\\
\(85\,264\)&\(292^{2}\)&\(199\,176\,704\)&\(584^{3}\)\\
\(91\,125\)&\(45^{3}\)&\(199\,176\,769\)&\(14\,113^{2}\)\\
\(91\,204\)&\(302^{2}\)&\(503\,284\,356\)&\(22\,434^{2}\)\\
\(97\,336\)&\(46^{3}\)&\(503\,284\,375\)&\(55^{5}\)\\
\(97\,344\)&\(312^{2}\)&\(2\,535\,525\,316\)&\(50\,354^{2}\)\\
\(131\,044\)&\(362^{2}\)&\(2\,535\,525\,376\)&\(76^{5}\)\\
\(131\,072\)&\(2^{17}\)&\(18\,821\,096\,000\)&\(2660^{3}\)\\
\(140\,608\)&\(52^{3}\)&\(18\,821\,096\,100\)&\(137\,190^{2}\)\\
\(140\,625\)&\(375^{2}\)&\(143\,384\,152\,904\)&\(5234^{3}\)\\
\(166\,375\)&\(55^{3}\)&\(143\,384\,152\,921\)&\(378\,661^{2}\)\\
\(166\,464\)&\(408^{2}\)&\(542\,939\,080\,312\)&\(8158^{3}\)\\
\(175\,561\)&\(419^{2}\)&\(542\,939\,080\,336\)&\(736\,844^{2}\)\\
\(175\,616\)&\(56^{3}\)&&\\
\bottomrule\end{tabular}\end{center}


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}\raggedright
\bibitem{BC} M. A. Bennett and I. Chen, \emph{Multi-Frey \(\Q\)-curves and the Diophantine equation \(a^2+b^6=c^n\)}, Algebra Number Theory \textbf{6} (2012), 707--730. \doi{10.2140/ant.2012.6.707}.
\bibitem{BCDY} M. A. Bennett, I. Chen, S. R. Dahmen and S. Yazdani, \emph{Generalized Fermat equations: a miscellany}, Int. J. Number Theory \textbf{11} (2015), 1--28. \doi{10.1142/S179304211530001X}.
\bibitem{BEN} M. A. Bennett, J. S. Ellenberg and N. C. Ng, \emph{The Diophantine equation \(A^4+2^\delta B^2=C^n\)}, Int. J. Number Theory \textbf{6} (2010), 311--338. \doi{10.1142/S1793042110002971}.
\bibitem{BG} M. A. Bennett and A. Ghadermarzi, \emph{Mordell's equation: a classical approach}, LMS J. Comput. Math. \textbf{18} (2015), 633--646, Table~5. \doi{10.1112/S1461157015000182}.
\bibitem{BS} M. A. Bennett and C. M. Skinner, \emph{Ternary Diophantine equations via Galois representations and modular forms}, Canad. J. Math. \textbf{56} (2004), 23--54. \doi{10.4153/CJM-2004-002-2}.
\bibitem{Brown} D. Brown, \emph{Primitive integral solutions to \(x^2+y^3=z^{10}\)}, Int. Math. Res. Not. IMRN (2012), no.~2, 423--436. \doi{10.1093/imrn/rnr022}.
\bibitem{Bruin} N. Bruin, \emph{The Diophantine equations \(x^2\pm y^4=\pm z^6\) and \(x^2+y^8=z^3\)}, Compos. Math. \textbf{118} (1999), 305--321. \doi{10.1023/A:1001529706709}.
\bibitem{Bruin03} N. Bruin, \emph{Chabauty methods using elliptic curves}, J. Reine Angew. Math. \textbf{562} (2003), 27--49. \doi{10.1515/crll.2003.076}.
\bibitem{Bruin05} N. Bruin, \emph{The primitive solutions to \(x^3+y^9=z^2\)}, J. Number Theory \textbf{111} (2005), 179--189. \doi{10.1016/j.jnt.2004.11.008}.
\bibitem{CS} I. Chen and S. Siksek, \emph{Perfect powers expressible as sums of two cubes}, J. Algebra \textbf{322} (2009), 638--656. \doi{10.1016/j.jalgebra.2009.03.010}.
\bibitem{Cohen} H. Cohen, \emph{Number Theory, Vol.~II, Analytic and Modern Tools}, Graduate Texts in Mathematics \textbf{240}, Springer, 2007. \doi{10.1007/978-0-387-49894-2}. \href{https://swc-math.github.io/aws/2006/06CohenExtract.pdf\#page=222}{Section~14.4.1, Case~2}.
\bibitem{Dahmen} S. R. Dahmen, \emph{Classical and modular methods applied to Diophantine equations}, Ph.D. thesis, Utrecht University (2008). \href{https://research-portal.uu.nl/en/publications/classical-and-modular-methods-applied-to-diophantine-equations/}{University record}.
\bibitem{Dahmen11} S. R. Dahmen, \emph{A refined modular approach to the Diophantine equation \(x^2+y^{2n}=z^3\)}, Int. J. Number Theory \textbf{7} (2011), 1303--1316. \doi{10.1142/S1793042111004472}.
\bibitem{DS} S. R. Dahmen and S. Siksek, \emph{Perfect powers expressible as sums of two fifth or seventh powers}, Acta Arith. \textbf{164} (2014), 65--100. \doi{10.4064/aa164-1-5}.
\bibitem{DG} H. Darmon and A. Granville, \emph{On the equations \(z^m=F(x,y)\) and \(Ax^p+By^q=Cz^r\)}, Bull. London Math. Soc. \textbf{27} (1995), 513--543. \doi{10.1112/blms/27.6.513}.
\bibitem{DM} H. Darmon and L. Merel, \emph{Winding quotients and some variants of Fermat's last theorem}, J. Reine Angew. Math. \textbf{490} (1997), 81--100. \doi{10.1515/crll.1997.490.81}. \href{https://perso.imj-prg.fr/loic-merel/wp-content/uploads/merel-pub/winding.pdf}{Authors' text}.
\bibitem{Ellenberg} J. S. Ellenberg, \emph{Galois representations attached to \(\Q\)-curves and the generalized Fermat equation \(A^4+B^2=C^p\)}, Amer. J. Math. \textbf{126} (2004), 763--787. \doi{10.1353/ajm.2004.0027}.
\bibitem{FNS} N. Freitas, B. Naskr\k{e}cki and M. Stoll, \emph{The generalized Fermat equation with exponents \(2,3,n\)}, Compos. Math. \textbf{156} (2020), 77--113. \doi{10.1112/S0010437X19007693}.
\bibitem{FS} N. Freitas and M. Stoll, \emph{The generalized Fermat equation \(x^2+y^3=z^{25}\)}, preprint (2025). \arxiv{2506.10667}.
\bibitem{Harron} R. Harron, \href{https://math.hawaii.edu/~rharron/research/Harron-PureCubicShapes.pdf}{\emph{The shapes of pure cubic fields}}, Proc. Amer. Math. Soc. \textbf{145} (2017), 509--524. \doi{10.1090/proc/13309}.
\bibitem{HS} Y. Hellegouarch, \href{https://math.berkeley.edu/~avizeff/Fermat/Hellegouarch-Schneps.pdf}{\emph{Invitation to the Mathematics of Fermat--Wiles}}, Academic Press, 2002, \S1.7, \mbox{Remark~1.7.1}, p.~18.
\bibitem{OldB} K. Z.-U. Hotta, \emph{The Beal conjecture under the theta inequality of inter-universal Teichm\"uller theory}, \mbox{ResearchGate} preprint, November 22, 2026. \doi{10.13140/RG.2.2.35368.94729}.
\bibitem{OldP} K. Z.-U. Hotta, \emph{An effective bound for Pillai's equation and the complete table for gaps up to 101}, \mbox{ResearchGate} preprint, November 25, 2026. \doi{10.13140/RG.2.2.13119.47523}.
\bibitem{Old} K. Z.-U. Hotta, \emph{The strong Fermat--Catalan conjecture and differences of perfect powers}, \mbox{ResearchGate} preprint, November 26, 2026. \doi{10.13140/RG.2.2.20328.51203}.
\bibitem{J257} M. Jaswal, \emph{The generalized Fermat equation \(x^2+y^5=z^7\)}, preprint, version~2, October~7,~2026. \doi{10.5281/zenodo.23223027}. \href{https://manvirjaswal.github.io/papers/x2-y5-z7/jaswal-generalized-fermat-257.pdf}{Full text}.
\bibitem{J259} M. Jaswal, \emph{The generalized Fermat equation \(x^2+y^5=z^9\)}, preprint (2026). \doi{10.5281/zenodo.23004659}.
\bibitem{J23n} M. Jaswal, \emph{New exponents for the generalized Fermat equation \(x^2+y^3=z^n\)}, preprint (2026). \doi{10.5281/zenodo.23088578}. \href{https://manvirjaswal.github.io/papers/x2-y3-zn/jaswal-generalized-fermat-2-3-n.pdf}{Full text}.
\bibitem{Mordell} The LMFDB Collaboration, \emph{Elliptic curves over \(\Q\)}, curves \href{https://www.lmfdb.org/EllipticCurve/Q/36/a/4}{36.a4} and \href{https://www.lmfdb.org/EllipticCurve/Q/144/a/3}{144.a3}.
\bibitem{Mih} P. Mih\u{a}ilescu, \emph{Primary cyclotomic units and a proof of Catalan's conjecture}, J. Reine Angew. Math. \textbf{572} (2004), 167--195. \doi{10.1515/crll.2004.048}.
\bibitem{Moore} D. Moore, \href{https://mathoverflow.net/questions/369988/the-fermat-catalan-conjecture-with-signature-2-n-4-n-ge4/370855}{Answer to \emph{The Fermat--Catalan conjecture with signature $(2,n,4)$, $n\ge4$}}, MathOverflow, September 4, 2020. Argument communicated by M. A. Bennett.
\bibitem{ERH} OpenAI, \emph{The extended Riemann hypothesis for Dedekind zeta functions},
\oai{The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions}.
\bibitem{OT} OpenAI, \oaifour{Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry}{Simultaneous adelic comparison and arithmetic tensor geometry}, preprint, December~14,~2026.
\bibitem{OH} OpenAI, \oaifour{Absolute-spectral-height-inequalities-on-the-projective-line}{Absolute spectral height inequalities on the projective line}, preprint, December~14,~2026.
\bibitem{OB} OpenAI, \oaifour{Beals-conjecture-and-primes-of-order-three}{Beal's conjecture and primes of order three}, preprint, December~14,~2026.
\bibitem{OW} OpenAI, \oaifour{The-Erdos-Mollin-Walsh-conjecture-and-gaps-in-powerful-progressions}{The Erd\H{o}s--Mollin--Walsh conjecture and gaps in powerful progressions}, preprint, December~14,~2026.
\bibitem{Poonen} B. Poonen, \emph{Some Diophantine equations of the form \(x^n+y^n=z^m\)}, Acta Arith. \textbf{86} (1998), 193--205. \doi{10.4064/aa-86-3-193-205}.
\bibitem{PSS} B. Poonen, E. F. Schaefer and M. Stoll, \emph{Twists of \(X(7)\) and primitive solutions to \(x^2+y^3=z^7\)}, Duke Math. J. \textbf{137} (2007), 103--158. \doi{10.1215/S0012-7094-07-13714-1}.
\bibitem{Putz} P. H. C. Putz, \emph{Enumeration of local and global \'etale algebras applied to generalized Fermat equations}, Ph.D. thesis, Vrije Universiteit Amsterdam, 2024. \doi{10.5463/thesis.832}.
\bibitem{Sik13} S. Siksek, \emph{Explicit Chabauty over number fields}, Algebra Number Theory \textbf{7} (2013), 765--793. \doi{10.2140/ant.2013.7.765}.
\bibitem{SS} S. Siksek and M. Stoll, \emph{Partial descent on hyperelliptic curves and the generalized Fermat equation \(x^3+y^4+z^5=0\)}, Bull. London Math. Soc. \textbf{44} (2012), 151--166. \doi{10.1112/blms/bdr086}.
\bibitem{SS15} S. Siksek and M. Stoll, \emph{The generalised Fermat equation \(x^2+y^3=z^{15}\)}, Arch. Math. (Basel) \textbf{102} (2014), 411--421. \doi{10.1007/s00013-014-0639-z}.
\bibitem{vKM} R. von K\"anel and B. Matschke, \emph{Solving \(S\)-unit, Mordell, Thue, Thue--Mahler and generalized Ramanujan--Nagell equations via Shimura--Taniyama conjecture}, preprint (2016). \arxiv{1605.06079}. \href{https://bmatschke.github.io/solving-classical-diophantine-equations/}{Authors' data}.
\end{thebibliography}
\end{document}